\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.2in,textheight=8.9in,
  hcentering,top=1.05in,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,booktabs,array}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,amsfonts,lmodern}
\usepackage{float}
\usepackage[hidelinks,unicode,bookmarksdepth=2]{hyperref}

\hypersetup{
  pdftitle={Finite-Key Parallel Two-Way Commuting-Operator Device-Independent Quantum Key Distribution against Type-III Side Information below (1-3/sqrt(17))/2 QBER},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Device-independent quantum key distribution, two-way advantage distillation, private direction processing, commuting von Neumann algebras, Type-III factors, CHSH monogamy, parallel repetition, sandwiched Renyi privacy amplification}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\calA}{{\mathcal{A}}}
\newcommand{\calB}{{\mathcal{B}}}
\newcommand{\calC}{{\mathcal{C}}}
\newcommand{\calE}{{\mathcal{E}}}
\newcommand{\calH}{{\mathcal{H}}}
\newcommand{\calI}{{\mathcal{I}}}
\newcommand{\calM}{{\mathcal{M}}}
\newcommand{\calR}{{\mathcal{R}}}
\newcommand{\calT}{{\mathcal{T}}}
\newcommand{\calV}{{\mathcal{V}}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\sgn}{\operatorname{sign}}

\title{\vspace{-1.8em}\large\bfseries Finite-Key Parallel \texorpdfstring{T\kern.045em wo}{Two}-Way Commuting-Operator Device-Independent\\[2pt]
Quantum Key Distribution against Type-III Side Information\\[2pt]
below $(1 - 3/\sqrt{17})/2$ QBER}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
We prove finite-key composable security for parallel two-way device-independent quantum key distribution at every real depolarizing QBER $0\le Q<Q_*$, where ${Q_*=(1-3/\sqrt{17})/2\approx13.619656\%}$.
The asymptotic key rate per device use is positive, with exponentially small acceptance-weighted soundness and honest-abort errors.
The rate excludes local computation and communication over the ideal authenticated classical channel.
Security holds against arbitrary simultaneous whole-word commuting-operator strategies with general von Neumann algebraic side information, including Type-III factors.
We assume no tensor decomposition, trace or sequential structure.
Raw visibility $V_0$ determines the equal-axis error $Q=(1-V_0)/2$.
Before testing the full correlation table, Bob may apply private signs of mean $s$ to bring the effective visibility $sV_0$ within tolerance of a rational target $v$.
Each parity combines signs sampled privately on a rational spherical grid using fresh public coordinates.
A rotated four-laboratory CHSH sum of squares gives the limiting remainder $R_{\mathrm{sph}}(v)=\frac{3}{2\sqrt{2}}\sqrt{1-v^2}$, which a two-way repetition check compares directly with $v$.
Hilbert $L^2$ hashing suffices independently of our sandwiched R\'enyi interpolation for $1<p\le2$.
Seven explicit existence certificates spanning $11.5\%$--$13.6\%$ QBER yield $2^{21}$ key bits on acceptance with both errors at most $2^{-2048}$ at impractical blocklengths.
For $0<v<1$, finite designs in the product-table CHSH relaxation permit strict gain at each positive Fourier degree exactly when $v>3/\sqrt{17}$.
\end{abstract}

\begingroup
\footnotesize
\vspace{-0.6em}
\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.08em \@plus\p@}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother
\setcounter{tocdepth}{1}
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\endgroup
\clearpage

\section{Introduction, Main Results, and Protocol}\label{sec:intro}

By the time Alice and Bob select a position for the key, their devices have answered every question in the experiment.
In parallel device-independent quantum key distribution (DIQKD), each device receives all $N$ settings at once and returns $N$ binary outcomes.
Even one answer may depend on the entire local input.
Alice, Bob and Eve act through pairwise commuting von Neumann algebras on a common Hilbert space.
Eve's algebra may be a Type-III factor. We assume neither a tensor decomposition across laboratories nor a sequence of channels.

How much can two-way discussion recover from a parity of small bias?
With four settings for Bob, the parity cost is governed by $R_4(v)=3-2\sqrt{2}\,v$ at target visibility~$v$.
The one-way entropy gain is quadratic in the bias, leading to $R_4(v)<v^2$.
If the parties form parities first and then require agreement of the noisy error signs, the log odds of the two common signs add across rows conditional on the complete words.
A number of rows proportional to the inverse bias suffices.
The comparison becomes $R_4(v)<v$, moving the boundary from $8.907\%$ to $10.8194\%$ QBER.
Table~\ref{tab:progression} shows the further gain from changing the measurement geometry.

\begin{table}[H]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lccc@{}}
\toprule
Protocol family & Critical visibility $v$ & Critical QBER $Q$ & Decimal \\
\midrule
One-way four-setting parity & $\sqrt{5} - \sqrt{2}$ & $(1 + \sqrt{2} - \sqrt{5})/2$ & $8.90728\%$ \\
Two-way four-setting parity & $\frac{3}{7}(2\sqrt{2} - 1)$ & $(5 - 3\sqrt{2})/7$ & $10.81942\%$ \\
\textbf{Spherical private-grid two-way parity} & $\mathbf{3/\sqrt{17}}$ & $\mathbf{(1 - 3/\sqrt{17})/2}$ & $\mathbf{13.61966\%}$ \\
\bottomrule
\end{tabular}
\caption{Strict noise boundaries by protocol family. The visibility in each comparison is the target $v$, with corresponding equal-axis error $(1-v)/2$. The inequalities give no assertion of achievability at equality.}
\label{tab:progression}
\end{table}

For the last row, the key settings themselves supply the weights in a spherical average.
Each laboratory has a rational grid of unit vectors in $\R^3$, with $m=48\cdot2^{128}$ labels at $d=24$.
For each occurrence in a parity row of length~$k$, the parties announce an independent uniform coordinate $j\in[3]$.
They privately draw independent signs of means $a p_{x,j}$ and $b_0 p_{y,j}$ from their outputs $a,b_0$ and axes $p_x,p_y$.
Only the independent test sample reveals setting labels.

Averaging the product over signs and coordinate gives $a b_0(p_x\cdot p_y)/3$.
At the honest target the correlation is $v\,p_x\cdot p_y$, and the mean square of the dot product is $1/3$.
Thus a fresh use has processed mean $c_*=v/9$, and $k$ independent fresh uses would give bias $c_*^k$.
With replacement, the exact bias conditional on the complete words is $c^k$ for their empirical processed mean $c$.
On~\eqref{eq:table-ok}, the bounds in~\eqref{eq:row-prob} control this power.

The same dot product enters the quadratic cost of a marked row in the doubled experiment.
We rotate a four-laboratory CHSH monogamy sum of squares over coupled orthonormal frames $(U,V)$ and $(W,Z)$.
The relative angle supplies the dot-product weight in the cross term without changing either frame law.
The limiting remainder is
\[
  R_{\mathrm{sph}}(v) = \inf_{t > 0} \frac{3}{2\sqrt{2}}\bigl(\sqrt{1 + t^2} - tv\bigr)
  = \frac{3}{2\sqrt{2}}\sqrt{1 - v^2}.
\]
With $L=\lceil8(9/v)^k\rceil$ rows the common factor $9^{-k}$ cancels from the comparison.
Thus $R_{\mathrm{sph}}(v)<v$, or equivalently $17v^2>9$, gives the strict range
\[
  v > v_* = \frac{3}{\sqrt{17}}, \qquad
  Q < Q_* = \frac{1 - 3/\sqrt{17}}{2} \in (0.13619656244550,\; 0.13619656244551),
\]
a gain of $2.800237\dots$ percentage points over the four-setting two-way boundary.

For fixed complete words the noisy error signs have probabilities $p_\pm=w(1\pm c^k/2)$, with $w=1/2$.
By convexity a group succeeds with probability $p_+^L+p_-^L\ge 2w^L$.
On words satisfying~\eqref{eq:table-ok}, the wrong-sign probability given success is $p_-^L/(p_+^L+p_-^L)\le e^{-7.8}$ by~\eqref{eq:row-prob}.
This gives an exponential tail in the number $h$ of retained groups, though successes can be rare.

Can a different local rule improve the crossing?
Section~\ref{sec:obstruction} answers this for the CHSH relaxation with product cross tables.
For $1/\sqrt{2}\le v<1$ and any nonempty set $J$ of Fourier degrees, the infimum in~\eqref{eq:O2} over finite designs with nonzero honest expression is $\min_{j\in J}(\rho_v/v)^j$, where $\rho_v=R_{\mathrm{sph}}(v)$.
The hemisphere kernel on $S^2$~\cite[Section~4]{BOV10} gives a simultaneous lower bound for the worst-case geometric mean of the diagonal costs. Finite grids approach the bound.
For $0<v<1$ and $J$ containing a positive degree, a finite design gives strict gain exactly when $v>3/\sqrt{17}$.
Degree zero alone never gives strict gain. Below $1/\sqrt{2}$ we prove only the absence of gain. The physical noise limit remains open.

\subsection{Parameters and main finite-key theorem}\label{sec:params}

The margin in the CHSH comparison must survive discretization.
Write $[m]=\{1,\dots,m\}$. For rationals $7/10\le v\le4/5$, $0<t\le2$ and an integer $d\ge24$, let
\begin{equation}\label{eq:param-defs}
\begin{aligned}
  \kappa &= 2^{-d},\qquad \gamma = 16\kappa,\qquad q = 2^{2d+16},\qquad m = 48 q^2,\qquad a_0 = 4d + 40, \\
  r_0 &= \frac{3}{2\sqrt{2}}\Bigl(\sqrt{1 + t^2} + 4\sqrt{2}\,\kappa + \gamma
    - t\bigl(v - \sqrt{2}(2\kappa + \gamma)\bigr)\Bigr).
\end{aligned}
\end{equation}
Thus $m<2^{a_0}$. A rational upper bound $r$ for the finite remainder $r_0$ and an integer parity length $k$ must satisfy
\begin{equation*}\label{eq:P}
  0 < r_0 \le r < v,\qquad k \ge a_0,\qquad 9(r/v)^k \le 2^{-25}. \tag{P}
\end{equation*}
The repetition length $L$ offsets the small bias, and the number $M$ of groups offsets the small success probability. We set
\begin{equation*}\label{eq:L}
\begin{aligned}
  c_* &= v/9,\qquad L = \bigl\lceil 8 c_*^{-k} \bigr\rceil,\qquad D = kL,\qquad w = 1/2,\qquad b = w^L, \\
  M &= 2h\,2^L,\qquad X = DM,\qquad N = 2^{30 a_0} X,\qquad \xi = \frac{1}{1000 D},
\end{aligned} \tag{L}
\end{equation*}
where $h \ge 2^{24}$ is any integer divisible by~$32$.
One \emph{use} means one simultaneous pair of binary-output device inputs, even if neither party subsequently samples that position.

\begin{theorem}[Finite-key composable security]\label{thm:main-finite}
Under~\eqref{eq:P} and~\eqref{eq:L}, the protocol of Section~\ref{sec:protocol} on $N$ device uses returns either an $h/8$-bit key or a common abort.
Uniformly over all whole-word commuting-operator strategies (with arbitrary von Neumann algebraic side information, including Type-III factors), the acceptance-weighted composable distance from an ideal uniform key with the actual public-and-side marginal (including abort) is at most $2^{-h/8192}$.
On the independent honest depolarized qubit table of visibility $v = 1 - 2Q$ (equal-axis pre-processed QBER~$Q$), the abort or disagreement probability is at most $2^{-h/8192}$.
The key rate on acceptance is
\[
  \frac{h/8}{N} = \frac{1}{16 \cdot 2^{30 a_0} D\,2^L} > 0.
\]
In particular, all seven parameter sets in Table~\ref{tab:certificates} satisfy~\eqref{eq:P} with $d = 24$ ($a_0 = 136$, $m = 48 \cdot 2^{128}$ input labels per laboratory, and three public processing coordinates per occurrence).
At $h = 2^{24}$, each of these seven instances uses $N = k L\,2^{4105 + L}$ device uses and produces $2^{21} = 2{,}097{,}152$ key bits on acceptance, with both composable error and honest abort probability at most $2^{-2048}$.
\end{theorem}

\begin{table}[H]
\centering
\footnotesize
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Pre-processed QBER $Q$ & Visibility $v$ & $t$ & $r$ & $k$ & Binary digits of $L$ \\
\midrule
$11.5\%$ & $0.770$ & $1.207$ & $0.67676$ & $256$ & $912$ \\
$12.0\%$ & $0.760$ & $1.169$ & $0.68936$ & $256$ & $916$ \\
$12.5\%$ & $0.750$ & $1.134$ & $0.70157$ & $512$ & $1{,}839$ \\
$12.8\%$ & $0.744$ & $1.113$ & $0.70872$ & $512$ & $1{,}845$ \\
$13.0\%$ & $0.740$ & $1.100$ & $0.71342$ & $1{,}024$ & $3{,}694$ \\
$13.5\%$ & $0.730$ & $1.068$ & $0.72491$ & $4{,}096$ & $14{,}847$ \\
\textbf{$13.6\%$} & $\mathbf{0.728}$ & $\mathbf{1.062}$ & $\mathbf{0.72717}$ & $\mathbf{32{,}768}$ & $\mathbf{118{,}883}$ \\
\bottomrule
\end{tabular}
\caption{Seven explicit finite-key existence certificates spanning $11.5\%$--$13.6\%$ equal-axis pre-processed QBER, with one reaching $13.6\%$. Each decimal in the $v, t, r$ columns is an exact rational, and $d = 24$ throughout. Already at $Q = 13.6\%$, $L$ has $118{,}883$ binary digits ($35{,}788$ decimal digits), so these are theoretical existence certificates rather than practical implementations.}
\label{tab:certificates}
\end{table}

Theorem~\ref{thm:open-range} in Section~\ref{sec:open-range} extends the rate and error guarantees to all real $0\le Q<(1-3/\sqrt{17})/2$.
Even the seven examples require $m\approx1.63\times10^{40}$ labels per laboratory.

\subsection{Security model and conventions}\label{sec:conventions}

The parties have independent private randomness, secure local classical computation and an ideal authenticated public classical channel.
Their input words and trusted coins are independent of the initial experiment.
Both devices return their entire output words before public discussion begins. They remain isolated during the experiment and inside the laboratories afterward.
Eve receives the full transcript and may measure her entire commuting von Neumann algebra.

The rate counts accepted key bits per device use. Authentication consumes no initial key in this model. Communication, local computation and trusted randomness are uncharged.
Uniform draws on specified finite sets are primitives. The parties may generate public samples locally and announce them. Every public random choice enters the transcript.
They may send all three binary hash matrices together. No computational efficiency is claimed.

Formally, a strategy consists of a state and arbitrary finite-outcome positive operator valued measures (POVMs, families of positive operators summing to the identity) for each \emph{whole} input word at each laboratory.
All Alice effects commute with all Bob effects, and both commute with Eve's von Neumann algebra $\calE$, with no type or dimension restriction.
Positivity of an operator means a nonnegative quadratic form, and complex Hilbert spaces have inner products linear in the second variable.
Given any state $\omega$ on the original concrete algebra, form its GNS representation $\pi$ by completing the quotient by the null space of $\omega(u^*v)$. The class $\Omega$ of $1$ is a unit vector. Positivity on $u+zv$ gives Cauchy--Schwarz, and $u^*c^*cu\le\|c\|^2 u^*u$ bounds left multiplication.
Write $\calE_0$ for the original side algebra and henceforth take $\calE=\pi(\calE_0)''$ in this representation. For represented device effects $A,B$, each outcome gives a normal positive functional on $\calE$, namely $c\mapsto\langle\sqrt{AB}\Omega,c\sqrt{AB}\Omega\rangle$.
All subsequent classical operations are sums and nonnegative reweightings of these functionals.
Eve's processing can be deferred to the end because she sends no information to the users and the laboratories remain isolated.
At each public prefix, summation over local user branches commutes with Eve's linear maps for that prefix. Iteration defers all such maps while retaining her private outcome registers.
On $\calE_0$ we use the full dual norm since the original state may be singular. Pullback along the contractive map $\pi$ gives $\|f\circ\pi\|_{\calE_0^*}\le\|f\|_{\calE_*}$ for every represented difference $f$.

In the image bicommutant, distance with public labels is half the sum of the predual norms of differences of the corresponding subnormalized functionals.
For a Hermitian functional, the supremum over contractions can be taken over self-adjoint contractions by adjusting a phase and taking the real part, and blockwise choice realizes the sum of norms to arbitrary precision.
The ideal key agrees on both sides, is uniform and independent on acceptance, and carries the real public and Eve marginal including abort.
A unital positive adjoint of any subsequent physical processing maps $[-1, 1]$ into itself, so this distance is nonincreasing under post-processing.
Replacing an event of probability~$e$ inside a common classical refinement costs at most~$e$ by the triangle inequality and positivity, and replacing a real state by one at distance~$e$ costs at most $2e$ when comparing with its own idealization by applying the same contraction to the marginal.
In particular, the distance retains the probability of acceptance. Normalizing on an arbitrarily rare acceptance event could amplify the error, and we make no such conditional guarantee.

\subsection{A finite rational set of directions}\label{sec:grid}

The grid must reproduce the honest second moments exactly, although it need only approximate the rotated CHSH inputs.
Let $\lambda$ be normalized surface area on the unit sphere $S^2\subset\R^3$.
Cylindrical coordinates $(z, u) \in [-1, 1] \times [0, 1)$ give the unit vector
\[
  \bigl(\sqrt{1 - z^2}\cos(2\pi u),\; \sqrt{1 - z^2}\sin(2\pi u),\; z\bigr).
\]
The tangent vectors are orthogonal with lengths $(1 - z^2)^{-1/2}$ and $2\pi(1 - z^2)^{1/2}$, so $\lambda = \frac{1}{2}\,dz\,du$ away from the null poles, and orthogonal transformations preserve $\lambda$ because they preserve tangent areas.
In particular, the scalar product of any fixed unit vector with a uniform spherical point is uniform on $[-1, 1]$.

Partitioning each of $[-1, 1]$ and $[0, 1)$ into $q$ equal half-open intervals (including the upper endpoint for $z$) gives $q^2$ cells.
For cell~$i$, let $p$ be the image of its midpoint.
We approximate $p$ by a rational unit vector $p_i\in S^2\cap\mathbb{Q}^3$ in a stereographic chart.
With $\epsilon=\sgn(p_3)$ (choosing $+1$ at $p_3=0$), let $u'=(u'_1,u'_2)$ approximate $u_p=(p_1,p_2)/(1+|p_3|)$ to within $2^{-(d+8)}$ in each coordinate by rationals. Then
\[
  p_i = \frac{\bigl(2 u'_1,\; 2 u'_2,\; \epsilon(1 - |u'|^2)\bigr)}{1 + |u'|^2}.
\]
Any rational table meeting this approximation tolerance works.
A deterministic construction uses the midpoint of each enclosing rational interval on first reaching width $2^{-(d+8)}$ while successively doubling precision $n = 2, 4, 8, \dots$. We compute $\pi = 4(\arctan(1/2) + \arctan(1/3))$ (positive angles summing below $\pi/2$ with tangent~$1$) using the first $n$ terms of $\sum_{j \ge 0} (-1)^j x^{2j+1}/(2j+1)$ with truncation error at most $x^{2n+1}/(2n+1)$ by integrating the finite geometric expansion of $1/(1+x^2)$.
Each partial sum lies between zero and its first term, so the approximate angle is at most $8(1/2+1/3)=20/3<8$.
We evaluate sine and cosine at that angle via degree-$n$ Taylor polynomials with error at most $8^{n+1}/(n+1)!$ plus the angle error, since their derivatives are bounded by~$1$. We intersect the enclosures with $[-1,1]$, bracket square roots by consecutive multiples of $2^{-n}$ via integer squares (clipping radii to $[0,1]$), and propagate interval bounds.
Since the diameter of a product of two intervals inside $[-1, 1]$ is at most the sum of their diameters and the denominator is at least~$1$, each chart coordinate interval has width at most $2^{-n} + 2(8^{n+1}/(n+1)! + 2 e_\pi)$, where $e_\pi$ is the total error bound for~$\pi$.
For $d = 24$, $n = 64$ already suffices. Only the resulting rational table is used by the protocol.

A setting label $x = (g, i)$ specifies one of the $48$ signed coordinate permutations $g$ and a cell $i \in [q^2]$, with unit axis $p_x = g p_i \in S^2 \cap \mathbb{Q}^3$.
Repeated geometric axes retain distinct labels so that the input distribution remains uniform on $[m]$ ($m = 48 q^2$).
Given $U \sim \lambda$ and an independent uniform signed permutation~$g$, setting $x = (g, \mathrm{cell}(g^{-1} U))$ couples a uniform label $x \in [m]$ to $U$ with
\begin{equation*}\label{eq:G}
  |p_x - U| \le \kappa,\qquad \E_x\bigl[p_{x, j} p_{x, l}\bigr] = \frac{\one_{j = l}}{3}. \tag{G}
\end{equation*}
Indeed, moving from $g^{-1} U$ to its cell midpoint shifts height, radius, and azimuth by at most $1/q$, $\sqrt{2/q}$, and $\pi/q$ (using $|\sqrt{A} - \sqrt{B}| \le \sqrt{|A - B|}$).
The inverse stereographic map takes $u_p$ to $p$, and expanding squares shows that the Euclidean distance between the images of $u, v \in \R^2$ is $2|u - v|/\sqrt{(1 + |u|^2)(1 + |v|^2)}$, so approximating $u_p$ adds at most $2\sqrt{2}\,2^{-(d+8)}$.
The total distance is strictly below $\kappa = 2^{-d}$ by~\eqref{eq:param-defs}.
Independent sign flips cancel off-diagonal second moments and coordinate permutations equalize the three diagonal squares whose sum is~$1$.

\subsection{Protocol}\label{sec:protocol}

Write $a, b_0 \in \{-1, 1\}$ for the raw device output signs.
For every ordered pair of setting labels $x, y \in [m]$, define the correlation-table statistic
\[
  T_{xy} = m^2\,\one_{\text{labels }(x, y)}\, a b_0.
\]
A bar denotes a sample average or, where stated, the empirical average over all $N$ positions.
Every sample of positions consists of independent uniform draws \emph{with replacement}, including across stages.
Every public draw, message, and decision belongs to the transcript.

\begin{enumerate}
\item \emph{Parallel invocation and full correlation-table test.}
Alice and Bob independently generate uniform setting words in $[m]^N$ and invoke their devices once to obtain sign words in $\{-1, 1\}^N$.
They publicly sample $M$ test positions and disclose both labels and signs there, aborting unless for every pair $(x, y) \in [m]^2$,
\[
  \bigl|\bar T_{xy} - v\, p_x \cdot p_y\bigr| \le \xi/2.
\]
\item \emph{Private directional sign processing and parity rows.}
They publicly sample $M$ groups, each consisting of $L$ rows of $k$ positions.
For \emph{each occurrence}, they publish an independent uniform coordinate $j \in [3]$.
Using her private setting label $x$ and output $a$ at that occurrence, Alice privately draws a sign of mean $a p_{x, j}$ (taking $+1$ with probability $(1 + a p_{x, j})/2$); Bob independently draws a sign of mean $b_0 p_{y, j}$.
Fresh independent private randomness is used at every occurrence, even when a position is sampled repeatedly.
Let $A_i, B_i \in \{-1, 1\}$ be Alice's and Bob's respective products of the $k$ processed signs in row~$i$ (equivalently, each party draws its row sign once with mean equal to the product of the $k$ occurrence means).
No raw settings are disclosed outside Step~1; the public coordinate $j \in [3]$ is chosen independently of the settings.
\item \emph{Two-way repetition check with private noise.}
In each group, Alice chooses a fresh private uniform sign $u \in \{-1, 1\}$ and announces $d_i = u A_i$ for all rows $i \in [L]$.
Bob privately draws independent signs $F_i \in \{-1, 1\}$ of mean $1/2$ (probability $3/4$ for $+1$ and $1/4$ for $-1$).
He announces \emph{success} precisely when all $d_i B_i F_i$ ($i \in [L]$) coincide, taking that common sign as his group bit while Alice takes~$u$.
Equivalently, all noisy error signs $A_i B_i F_i$ take a common value $z \in \{-1, 1\}$, and Bob holds $uz$; neither the success flag nor $z$ depends on~$u$.
\item \emph{Selection, reconciliation, verification, and privacy amplification.}
The parties abort if fewer than $h$ groups succeed. Otherwise they retain the first $h$ successes in order.
Under the identification of a bit $i$ with $(-1)^i$, their strings are $V,V'\in\F_2^h$.
They publish independent uniform binary matrices $P \in \F_2^{(h/2) \times h}$, $J_0 \in \F_2^{(h/8) \times h}$, and $K \in \F_2^{(h/8) \times h}$, together with $PV$ and $J_0 V$ (all operations over $\F_2$).
Bob searches for a unique string $\widehat{V} \in \F_2^h$ of syndrome $P\widehat{V} = PV$ at Hamming distance at most $h/32$ from $V'$, failing if none or more than one exists.
He accepts only if $J_0 \widehat{V} = J_0 V$ and announces this decision.
Upon acceptance, Alice outputs $KV$ and Bob outputs $K\widehat{V}$.
\end{enumerate}

\subsection{Proof outline}\label{sec:outline}

The test samples words that the devices have already produced.
On the full-word event~\eqref{eq:table-ok}, the empirical processed mean $c$ is close to $v/9$.
Lemma~\ref{lem:spot} bounds the joint probability that the test passes and this event fails.

The difficulty is to bound Eve's information without losing the small probability of selection.
Modular conjugation turns a quadratic cost into an average over two commuting experiments.
For each Fourier support we expose the record outside the marked rows.
On good doubled words the missing draws in~\eqref{eq:doubled-avg} cost order $(r/9)^k$ per marked row.
The unmarked rows must still produce the prescribed common signs, supplying the selection factor.

The sum in~\eqref{eq:fourier-bound} uses one reference for all supports.
Orthogonality restores the masks in~\eqref{eq:masked-cost}, to which the Hilbert estimate~\eqref{eq:hash-l2} applies directly.
Translation by the true word makes correct decoding a test on the errors. Independent verification bounds acceptance of a wrong candidate.

\subsection{Related work and positioning}\label{sec:related}

\paragraph{Advantage distillation and noise-tolerance benchmarks.}
Maurer~\cite{Mau93} showed how interactive discussion can give the legitimate parties an advantage in a classical source model. In device-dependent QKD, Gottesman and Lo~\cite{GL03} combined pair rejection (B steps) with triple parities (P steps). With equal bit and phase error rates, the one-way CSS rate $1-2h_2(Q)$ in Shor and Preskill~\cite{SP00} vanishes at about $11\%$.
For repetition on raw outcomes under i.i.d.\ collective attacks, Tan, Lim and Renner~\cite{TLR20} used a semidefinite bound to reach about $9.1\%$ with two optimized settings per party. Stasiuk, L\"utkenhaus and Tan~\cite{SLT25} used quantum Chernoff divergence to reach $9.56\%$ in case~3, with four settings per party. They left extension to coherent attacks open.
Hahn, Tan and Brown~\cite{HTB24} improved the Petz--R\'enyi estimates for cases~1 and~2 of~\cite{SLT25}, obtaining $8.78\%$ for two CHSH settings per party and $8.38\%$ with an extra aligned key setting for Bob.
With one-way noisy preprocessing~\cite{KGR05}, Tan et al.~\cite{Tan22} certified $9.33\%$ asymptotically and gave a sequential finite-size analysis. Their $9.57\%$ upper bound concerns the protocol family studied in~\cite[Section~5.6]{Tan22}.

\paragraph{Announced-setting upper bounds versus private key settings.}
Farkas et al.~\cite[equations~(12)--(13)]{FBL21} considered standard protocols in which both parties announce their settings. For CHSH with an aligned key setting, their zero-key bound gives $v\simeq0.744521$ ($Q\simeq12.774\%$). For arbitrary projective measurements on a two-qubit Werner state their local-model input gave $v\simeq0.726291$ ($Q\simeq13.685\%$).
Designolle et al.~\cite{Des23} subsequently raised the certified local visibility from about $0.6829$ to $0.6875$, so the second comparison is historical. \L ukanowski et al.~\cite[Sections~2.1 and~2.4]{LBF23} discuss one-way and interactive bounds with publicly announced settings.
Our test uses a spherical dictionary and keeps the key settings private except for test overlap. The standard announced-setting CHSH bound therefore does not apply. An earlier example of partial disclosure is the protocol of Ac\'in, Gisin and Masanes~\cite{AGM06}, where Bob announces his settings and Alice keeps hers private under individual no-signaling attacks.

\paragraph{Parallel DIQKD, commuting operators, and recent developments.}
Raz~\cite{Raz98} proved exponential decay under parallel repetition for classical two-prover one-round games of value below one. Holenstein~\cite{Hol09} simplified the proof and proved a separate bound in terms of the no-signaling value.
For parallel DIQKD, Jain, Miller, and Shi~\cite{JMS20} achieved constant noise tolerance and linear key rate via a doubled Magic Square collision-entropy argument in finite-dimensional tensor-product registers, and Vidick~\cite{Vid17} gave a parallel-repetition proof for an immunized Magic Square game.
Entropy accumulation~\cite{DFR20} uses sequential channels and a Markov condition, as in the finite-key analyses of~\cite{AFDFRV18,ARV19}. Generalized accumulation~\cite{MFSR24} uses a channel non-signaling condition. Whole-word measurements need not supply these round channels.
Marwah and Dupuis~\cite{MD25} analyze parallel CHSH DIQKD with tensor-product registers using anchored repetition and unstructured approximate entropy accumulation.
For commuting operators, Ko\ss mann, Schwonnek, Liu and Cheng~\cite{KSLC26} prove a dilation theorem preserving side information and a convergent entropy hierarchy for the asymptotic i.i.d.\ analysis. Goel~\cite{Goe26} obtains a cubic deviation exponent for parallel repetition of finite two-player one-round games, with constants depending on the question law and answer alphabet.
In our setting, conditioning on a record of the public discussion can change the law of the settings themselves. The filtered moment bound below controls this change for simultaneous word measurements.
Han et al.~\cite{HBKZZ26} obtain a zero-to-positive change in a one-way rate by wiring independent copies through local parities. For sequential devices, Sandfuchs and Renner~\cite{SR26} sample one round per block to handle memory. V\'ertesi~\cite{Ver26} uses Bob's private choices and sampling after the last measurement to extract key from bound entanglement.
Wu and Peng~\cite{WP27five} obtain label-free parallel CHSH key distribution through $5\%$ aligned QBER with three Bob settings. Peng and Wu~\cite{PW27part2} give parallel randomness expansion for every fixed CHSH violation, a Gaussian dispersion result for a symmetric six-line game and a key-rate example at $2.8\%$ relative CHSH flips.

\paragraph{CHSH monogamy, Grothendieck kernels, and noncommutative $L^p$ hashing.}
Toner and Verstraete~\cite{TV06} prove the three-party CHSH disk for two common observables at the shared party. Section~\ref{sec:four-party} derives a commuting four-laboratory sum of squares and averages it over spherical frames to recover the dot-product kernel.
In Section~\ref{sec:obstruction} an elementary projection gives $Z(x,y)\succeq\frac34\,x\cdot y$, the rank-three case of the arcsine-kernel inequality of Bri\"et, de Oliveira Filho and Vallentin~\cite[Section~4]{BOV10}.
Berta, Furrer and Scholz~\cite{BFS16} prove smooth-entropy privacy amplification for von Neumann side information. Jen\v{c}ov\'a~\cite{Jen18} uses Kosaki's interpolation spaces~\cite{Kos84} for sandwiched R\'enyi divergences. Berta, Scholz and Tomamichel~\cite{BST18} use Araki--Masuda vector norms. Dupuis~\cite{Dup23} treats unsmoothed hashing for $1<p\le2$ in finite dimensions.
Our proof of modular conjugation in Section~\ref{sec:hilbert} uses Takesaki's resolvent estimate (compare Sorce's modern exposition~\cite{Sor23}), and Corollary~\ref{cor:l2-endpoint} shows that the quadratic $p = 2$ Hilbert endpoint alone suffices for finite-key security.

\section{Hilbert Space Details and Modular Conjugation}\label{sec:hilbert}

How can a quadratic cost on Eve's algebra be expressed as an expectation over two experiments?
A Type-III factor admits no faithful normal semifinite trace.
In standard form, modular conjugation $J$ carries each device effect $E$ to a commuting effect $JEJ$ and fixes the representing vector.
We prove the domain and commutation properties needed for this construction.

\subsection{Elementary functional calculus}\label{sec:calculus}

The closest point in a nonempty closed convex set exists whenever the infimum distance is finite: a minimizing sequence is Cauchy by the parallelogram identity and the midpoint property.
This yields orthogonal projections onto closed subspaces and the vector representation of bounded linear functionals by projecting onto the kernel and using the one-dimensional orthogonal complement (the zero functional is immediate).
Bounded sesquilinear forms therefore define bounded operators, and the same facts hold for Hilbert-space completions.

For $0 \le T \le 1$, the form Cauchy--Schwarz inequality gives $\|Tu\|^2 \le \langle u, Tu \rangle$, and in particular $T(1 - T) \ge 0$.
Square roots of positive contractions can be formed via the binomial series for $1 - \sqrt{1 - z}$, whose coefficients are nonnegative and sum to~$1$ (expand by differentiation for $0 \le z < 1$ and increase $z$ to~$1$): subtracting the series at $1 - T$ from~$1$ produces a positive operator (since powers of a positive contraction are positive contractions by even and odd factorization) whose square is~$T$.
Commuting positive factors therefore have a positive product.
For any polynomial $f$ on $[0, 1]$, its Bernstein sums
\[
  \sum_{j=0}^m f(j/m) \binom{m}{j} T^j (1 - T)^{m-j}
\]
converge in norm to $f(T)$.
Indeed, expanding a monomial $j^d$ in falling factorials yields leading coefficient~$1$, and the Bernstein sum for a falling factorial of degree~$l$ equals $(m)_l T^l$ by factorial cancellation.
Hence nonnegative polynomials on $[0, 1]$ yield positive operators, and applying this to $\|f\|_\infty^2 - |f|^2$ gives the sup-norm bound.
For continuous functions on $[0, 1]$, the scalar Bernstein sums converge uniformly by uniform continuity and the binomial variance $t(1 - t)/m$ (splitting at distance $\varepsilon$ and bounding the outside weight by $1/(4m\varepsilon^2)$).
This gives the continuous functional calculus, including multiplicativity and positivity via uniform limits; translation and scaling extend it to all bounded self-adjoint operators.

Support projections of positive operators~$B$ are strong limits of $B(B + \varepsilon)^{-1}$ as $\varepsilon \downarrow 0$, verified on $\ker B$ and on the dense range in $(\ker B)^\perp$.
Spectral cutoffs above a real level~$c$ are defined as the support projections of $(T - c)_+$; they commute with every operator commuting with~$T$, and the operator inequalities on the two parts follow by multiplying by the positive and negative parts of $T - c$, whose product vanishes.
In particular, every bounded operator admits a polar decomposition $Y = V|Y|$ with $|Y| = \sqrt{Y^* Y}$ and partial isometry $V = \text{s-lim}_{\varepsilon \downarrow 0} Y(|Y| + \varepsilon)^{-1}$ acting by $|Y|u \mapsto Yu$ on the closed initial space and zero on $\ker |Y|$.
All these constructions stay within double commutants.
For an injective positive contraction~$T$ with $1 - T$ injective, spectral cutoffs to compact subintervals exhausting $(0, 1)$ converge strongly to~$1$ by the support calculation.
We define possibly unbounded continuous functions on $(0, 1)$ by taking limits on these cutoffs (equivalently, decomposing into orthogonal successive differences, acting by bounded functions on each piece, and requiring a square-summable output).
This prescription produces closed operators, computes adjoints by complex conjugation of the function (tested on vectors supported on finitely many pieces), justifies functional identities on common domains, and yields approximation in each graph norm by compact cutoffs.

For a unital self-adjoint algebra $\calR$, its double commutant is denoted $\calR''$; the identity $\calR''' = \calR'$ is immediate.
Orthogonal projections onto $\overline{\calR u}$ commute with $\calR$ by adjoint invariance.
Throughout, von Neumann algebras are taken in double-commutant form.

\subsection{The modular conjugation lemma}\label{sec:conjugation}
The star map on the orbit of a cyclic and separating vector need not preserve lengths. Its polar decomposition separates this change of length from the conjugation that supplies the second experiment.
\begin{lemma}[Modular conjugation]\label{lem:conj}
Let $\calA = \calA''$ have a cyclic and separating unit vector $\omega$ (meaning $\calA\omega$ is dense and $a\omega = 0 \implies a = 0$ for $a \in \calA$).
Let $S$ be the closure of $a\omega \mapsto a^*\omega$ on $\calA\omega$.
Then there exist a positive injective operator $\Delta$ and an antiunitary involution $J$ such that
\[
  S = J\Delta^{1/2},\qquad S^* = J\Delta^{-1/2},\qquad J\omega = \omega,\qquad J\calA J = \calA'.
\]
Moreover, the closure of the analogous star map for $\calA'$ is $S^*$.
\end{lemma}

\begin{proof}
The orthogonal projection onto $\overline{\calA'\omega}$ belongs to $\calA$ and fixes $\omega$, so it equals~$1$; by cyclicity, $\omega$ is also separating for $\calA'$.
For antilinear adjoints the defining identity is $\langle u, Sv \rangle = \langle v, S^* u \rangle$.
On the two algebraic domains $\calA\omega$ and $\calA'\omega$, this holds for the two star maps by commutation, so density gives closability of both maps by testing any purported vertical limit against the opposite domain.
The closed graph of~$S$ is invariant under swapping its two entries, so $S^2 = 1$ on $\dom(S)$.

To identify the closure of the commutant star map with $S^*$, let $S^*\zeta = \eta$.
The linear map $T_0 \colon a\omega \mapsto a\zeta$ has adjoint extending $a\omega \mapsto a\eta$, as seen by applying the antilinear adjoint identity to $a^* b\omega$.
Its closure~$T$ commutes on its domain with all unitaries in $\calA$.
For $t > 0$, minimize $\|x - u\|^2 + t\|Tx\|^2$ on the graph of~$T$ and denote the minimizer by $R_t u$.
Projection yields a linear contraction satisfying
\[
  \langle y, R_t u \rangle + t \langle Ty, T R_t u \rangle = \langle y, u \rangle.
\]
Hence $R_t$ is self-adjoint, $T R_t$ is bounded, and both lie in $\calA'$ by uniqueness and unitary invariance (unitaries span any unital operator algebra closed under the continuous calculus, since a self-adjoint contraction~$c$ is the real part of $c + i\sqrt{1 - c^2}$).
Comparing with $x = u$ on the dense domain $\dom(T)$ gives $R_t \to 1$ strongly.
For $u \in \dom(T)$, we have $\|T R_t u\| \le \|Tu\|$ and $T R_t u \to Tu$ weakly (tested on the dense adjoint domain); expanding the squared difference yields strong convergence.
Also $(T R_t)^* \omega = R_t \eta$.
Taking $u = \omega$ proves that $\calA'\omega$ is a core for $S^*$.

For the polar decomposition, equip $\dom(S)$ with the graph inner product $\langle u, v \rangle + \langle Sv, Su \rangle$ and norm $(\|u\|^2 + \|Su\|^2)^{1/2}$.
Let $I$ be the inclusion of this graph Hilbert space into the original space, and set $C = I I^*$.
Both $C$ and $1 - C$ are injective: $I$ has dense range, and $I^* I$ has no fixed vector because $\ker S = \{0\}$, while a fixed vector for~$C$ would yield one for $I^* I$.
The map $I^* u \mapsto \sqrt{C}\,u$ extends by density and norm equality to a unitary onto the original space.
Under this identification, $I = \sqrt{C}$, and the graph involution $u \mapsto Su$ becomes an antiunitary involution~$J$ interchanging $C$ and $1 - C$ (since it swaps the two terms in the squared graph norm).
Setting $\Delta = (1 - C)/C$ gives $S = J\sqrt{(1 - C)/C} = J\Delta^{1/2}$ on $\dom(S) = \ran\sqrt{C}$, and the cutoff calculus gives $S^* = J\Delta^{-1/2}$.
Since both star maps fix $\omega$, we have $\Delta\omega = \omega$ and $J\omega = \omega$.

We next prove $J\calA J = \calA'$. We use Takesaki's resolvent estimate in the form discussed by Sorce~\cite{Sor23}. At $z=-\lambda$ the factor $[2(|z|-\RePart z)]^{-1/2}$ becomes $1/(2\sqrt{\lambda})$. We include the argument since we need a bound uniform on compact spectral bands.
For $T' \in \calA'$ and $\lambda > 0$, put $u = (\lambda + \Delta)^{-1} T'\omega$.
We claim that there exists $y \in \calA$ satisfying
\begin{equation}\label{eq:resolvent}
  y\omega = u,\qquad \|y\| \le \frac{\|T'\|}{2\sqrt{\lambda}},\qquad
  \langle z\omega, T'\omega \rangle = \lambda\langle z\omega, y\omega \rangle + \langle y^*\omega, z^*\omega \rangle
  \quad (z \in \calA).
\end{equation}
By the polar construction, the form identity holds with $u, Su$ in place of $y\omega, y^*\omega$.
Approximate $(u, Su)$ in graph norm by $(y_n\omega, y_n^*\omega)$ with $y_n \in \calA$, producing an error $o(1)$ uniformly over $\|z\| \le 1$.
Fix any $c > \|T'\|/(2\sqrt{\lambda})$, and let $z$ be the polar partial isometry of $y_n$ restricted to the spectral cutoff $|y_n| > c$, with initial and final projections $p, q \in \calA$.
Writing $\omega(a) = \langle \omega, a\omega \rangle$, we have $z^* y_n = |y_n|p \ge cp$ and $y_n z^* \ge cq$, so the approximating right-hand side is at least $c(\lambda\omega(p) + \omega(q))$.
Meanwhile, commuting $p$ with $T'$ and inserting $q$ bounds the modulus of the left-hand side by $\|T'\|\sqrt{\omega(p)\omega(q)}$.
Since $2\sqrt{\lambda\omega(p)\omega(q)} \le \lambda\omega(p) + \omega(q)$, the positive quantity $(c - \|T'\|/(2\sqrt{\lambda}))(\lambda\omega(p) + \omega(q))$ is bounded by the uniform $o(1)$ error, so both $\omega(p)$ and $\omega(q)$ vanish as $n \to \infty$.
Deleting that polar part leaves operators of norm at most~$c$ having the same weak limit on $\omega$, because the deleted vectors are bounded and supported on~$q$, and $q \to 0$ strongly by testing on $\calA'\omega$.
Matrix elements of the truncated operators then converge on the dense subspace $\calA'\omega$ by commutation, hence everywhere by the uniform norm bound.
The weak limit~$y$ commutes with $\calA'$ (so $y \in \calA$), is unique by separation, and satisfies $\|y\| \le c$; letting $c \downarrow \|T'\|/(2\sqrt{\lambda})$ establishes~\eqref{eq:resolvent}.

Set $Y_\lambda = J y^* J \in J\calA J$.
Substituting $z = b_1^* a_1$ into~\eqref{eq:resolvent} yields, for all $a = a_1\omega$ and $d = b_1\omega$ in $\dom(\Delta^{1/2}) \cap \dom(\Delta^{-1/2})$,
\begin{equation}\label{eq:half-power}
  \langle a, T' d \rangle
  = \lambda \langle \Delta^{-1/2} a, Y_\lambda \Delta^{1/2} d \rangle
  + \langle \Delta^{1/2} a, Y_\lambda \Delta^{-1/2} d \rangle.
\end{equation}
Indeed, without its scalar coefficient the first term is
\[
  \langle a, b_1 y\omega \rangle
  = \langle y^* b_1^* \omega, S^* a \rangle
  = \langle y^* J\Delta^{1/2} d, J\Delta^{-1/2} a \rangle
  = \langle \Delta^{-1/2} a, Y_\lambda \Delta^{1/2} d \rangle,
\]
and the second term is
\[
  \langle a_1 y^*\omega, d \rangle
  = \langle S^* d, y a_1^*\omega \rangle
  = \langle J\Delta^{-1/2} d, y J\Delta^{1/2} a \rangle
  = \langle \Delta^{1/2} a, Y_\lambda \Delta^{-1/2} d \rangle.
\]
Such vectors are dense in the joint graph norm of $\Delta^{1/2}$ and $\Delta^{-1/2}$.
To see this, set $f(t) = (1 + t)^{-1} - 2(2 + t)^{-1} = -t / ((1 + t)(2 + t))$; by~\eqref{eq:resolvent}, $f(\Delta)\calA'\omega \subseteq \calA\omega$, while $f(t)$ is nowhere vanishing on $(0, \infty)$ and $f(t), t^{\pm 1/2} f(t)$ are bounded, so approximating the inverse image of any compact spectral-cutoff vector by elements of $\calA'\omega$ gives the required density.
Thus~\eqref{eq:half-power} holds on the entire joint domain.

On any compact spectral cutoff $P$ of $\Delta$, write $D_0 = \Delta|_P$ and denote compressions by subscripts~$P$.
Multiplying~\eqref{eq:half-power} on both sides by the half powers yields
\[
  D_0 Y_{\lambda, P} + \lambda Y_{\lambda, P} D_0 = \sqrt{D_0}\, T'_P \sqrt{D_0}.
\]
Differentiating $e^{-s D_0} Y_{\lambda, P} e^{-s \lambda D_0}$ and integrating over $s \in [0, \infty)$ (the upper endpoint vanishes because $D_0$ is bounded below) with $s = e^p$ and $\lambda = e^u$ gives
\[
  e^{u/2} Y_{e^u, P} = \int_{\R} g(p)\, T'_P\, g(p + u)\,dp,
  \qquad g(p) = \sqrt{e^p D_0}\,\exp(-e^p D_0).
\]
These integrals converge absolutely on the cutoff, and $\int_{\R} g(p)\,dp = c_0 I$ where $0 < c_0 = \int_0^\infty e^{-t} t^{-1/2}\,dt < \infty$.
Integrate the displayed identity in~$u$ against the triangular weight $(1 - |u|/R)_+$.
On the full Hilbert space, the weak integral belongs to $J\calA J$ by~\eqref{eq:resolvent}, continuity on cutoffs, and the local uniform bound.
Using the positive factorization
\[
  (1 - |p - q|/R)_+ = \frac{1}{R} \int_{\R} \one_{[l, l+R]}(p)\,\one_{[l, l+R]}(q)\,dl,
\]
the compressed integral becomes $R^{-1} \int_{\R} G_l T'_P G_l\,dl$, where $0 \le G_l = \int_l^{l+R} g(p)\,dp \le c_0 I$ and $R^{-1} \int_{\R} G_l^2\,dl \le c_0^2 I$.
Scalar Cauchy--Schwarz on matrix elements bounds its norm by $c_0^2 \|T'\|$ uniformly in $R$ and $P$, and this uniform bound passes to the full space by density.
On each compact cutoff~$P$, the integral converges to $c_0^2 T'_P$ as $R \to \infty$ by absolute convergence, hence weakly on the full space by the uniform bound.
Therefore $\calA' \subseteq J\calA J$.
Repeating the argument for $\calA'$, whose star map was shown above to share the same antiunitary involution~$J$, gives the reverse inclusion and completes the proof.
\end{proof}

\section{Symmetric Quadratic Forms and the \texorpdfstring{T\kern.045em wo}{Two}-Copy Realization}\label{sec:forms}

Jain, Miller, and Shi~\cite{JMS20} express a collision quantity through a doubled game in finite-dimensional tensor-product registers.
For a general normal reference $\mu$, the values $\mu(c^*c)$ and $\mu(cc^*)$ can differ. For each $t > 0$ we take the infimum over decompositions $c = a + d$ in $\calE$ and integrate the resulting cost.

Normal functionals on $\calE$ form the norm-closed space generated by vector functionals (in our protocol all starting functionals are vector functionals or finite sums thereof).
For a positive normal reference $\mu$ and a linear functional~$f$ on $\calE$, define
\begin{equation}\label{eq:B-and-C}
\begin{aligned}
  B_\mu(c) &= \frac{1}{\pi} \int_0^\infty t^{-1/2}
    \inf_{a + d = c} \bigl\{\mu(a^* a) + t^{-1}\mu(d d^*)\bigr\}\,dt, \\
  \calC_\mu(f) &= \sup_{c \in \calE} \bigl\{2\RePart f(c) - B_\mu(c)\bigr\}.
\end{aligned}
\end{equation}
All operators $a, d, c$ belong to $\calE$.
When $\mu = 0$, only $f = 0$ has finite cost (equal to~$0$).

\begin{lemma}[Properties of the symmetric form and dual cost]\label{lem:form-props}
The functional $B_\mu$ is a nonnegative quadratic form satisfying $B_\mu(c) \le \mu(1)\|c\|^2$, and $\calC_\mu(f)$ is the square of the dual Hilbert norm (possibly infinite).
With zero-reference cases interpreted as above,
\begin{equation}\label{eq:C-props}
  \|f\|^2 \le \mu(1)\,\calC_\mu(f),\qquad
  \calC_{\sum_j \mu_j}\!\Bigl(\sum_j f_j\Bigr) \le \sum_j \calC_{\mu_j}(f_j),\qquad
  \calC_{\lambda\mu}(f) = \lambda^{-1}\calC_\mu(f) \quad (\lambda > 0).
\end{equation}
Enlarging the reference in positive order decreases the cost.
On a finite classical direct sum the costs add, $\calC_\mu(\mu) = \mu(1)$, and $(\mu, f) \mapsto \calC_\mu(f)$ is lower semicontinuous under simultaneous norm convergence.
\end{lemma}

\begin{proof}
Complete the direct sum for the two seminorms in~\eqref{eq:B-and-C} after quotienting by their null spaces.
For each $t > 0$, the infimum is the squared distance from $(c, 0)$ to the closure of $\{(a, -a) : a \in \calE\}$ in this Hilbert space, hence quadratic in~$c$.
Testing $a = \alpha c$, $d = (1 - \alpha)c$ and minimizing over $\alpha \in [0, 1]$ gives the scalar majorant $\mu(1)\|c\|^2/(1 + t)$, whose weighted integral against $\pi^{-1} t^{-1/2}\,dt$ equals $\mu(1)\|c\|^2$ via $t = s^2$.
Optimizing over complex scalar multiples of~$c$ identifies $\calC_\mu(f)$ with the squared dual norm (including the null-space convention).
Because $B_\mu$ is superadditive and monotone increasing in~$\mu$ by the infimum, $\calC_\mu$ satisfies~\eqref{eq:C-props} and decreases under positive-order reference enlargement.
Cauchy--Schwarz in $\mu$ lower-bounds the unweighted integrand by $|\mu(c)|^2/(\mu(1)(1+t))$ with equality at $c = 1$, giving $\calC_\mu(\mu) = \mu(1)$.
Finite direct sums separate inside both the infimum and the supremum.
For fixed~$c$, the infimum is upper semicontinuous in~$\mu$ and continuous in $t > 0$ (by comparing the two coefficients at nearby points).
Using the integrable majorant $\mu(1)\|c\|^2/(1 + t)$ to control the tails uniformly and taking decreasing suprema of sequence tails on compact intervals shows upper semicontinuity of $\mu \mapsto B_\mu(c)$, hence joint lower semicontinuity of the supremum $\calC_\mu(f)$.
\end{proof}
For a cyclic and separating vector the integral gives the squared norm of a quarter-power vector. Duality places the opposite quarter power on the device side, leading to a joint expectation.
\begin{lemma}[Two-copy realization]\label{lem:realization}
Suppose $\calM$ and $\calE = \calM'$ act on a Hilbert space with a common cyclic and separating unit vector $\omega$.
For the vector state $\mu(c) = \langle \omega, c\omega \rangle$ on $\calE$ and $f(c) = \langle \omega, D c \omega \rangle$ with $D = D^* \in \calM$,
\begin{equation}\label{eq:realization}
  B_\mu(c) = \|\Delta_\calE^{1/4} c\omega\|^2, \qquad
  \calC_\mu(f) = \langle \omega, D J D J \omega \rangle.
\end{equation}
In particular, when $D = \sum_i s_i E_i$ for a POVM $(E_i)$ in $\calM$ ($E_i \ge 0$, $\sum_i E_i = 1$) and signs $s_i \in \{-1, 1\}$ (or real payoffs $s_i \in \R$), $\calC_\mu(f)$ equals the expectation of the product $s_i s_j$ under the joint probability law $\langle \omega, E_i J E_j J \omega \rangle$ of two commuting experiments, the second using the conjugate effects $J E_j J$.
Multiplying both $\mu$ and $f$ by a common positive mass~$p$ multiplies both sides of the second identity by~$p$.
\end{lemma}

\begin{proof}
In~\eqref{eq:B-and-C}, using the core $\calE\omega$ for $S_\calE$ from Lemma~\ref{lem:conj}, we minimize $\|c\omega - u\|^2 + t^{-1}\|\Delta_\calE^{1/2} u\|^2$ over $u \in \dom(\Delta_\calE^{1/2})$.
Completing the square gives the unique minimizer $u = t(t + \Delta_\calE)^{-1} c\omega$ and minimum value $\langle c\omega, \Delta_\calE (t + \Delta_\calE)^{-1} c\omega \rangle$.
Integrating $\pi^{-1} t^{-1/2} \lambda / (t + \lambda)\,dt = \sqrt{\lambda}$ first on compact spectral cutoffs and then summing nonnegative orthogonal pieces proves $B_\mu(c) = \|\Delta_\calE^{1/4} c\omega\|^2$.
The vectors $\Delta_\calE^{1/4} c\omega$ ($c \in \calE$) are dense by compact cutoffs, the core property, and $\sqrt{\lambda} \le 1 + \lambda$.
Because $\Delta_\calM = \Delta_\calE^{-1}$, the representing vector for $f$ in the dual of the $B_\mu$-completion is $\Delta_\calM^{1/4} D\omega$, whose squared norm is $\langle D\omega, \Delta_\calM^{1/2} D\omega \rangle = \langle D\omega, J D\omega \rangle = \langle \omega, D J D J \omega \rangle$ by Lemma~\ref{lem:conj} and self-adjointness of~$D$.
Commutation and positivity make the joint weights $\langle \omega, E_i J E_j J \omega \rangle$ nonnegative, and the two POVM sums give total mass~$1$; the marginals agree since $J\omega = \omega$, and expanding $D J D J$ gives the claimed expectation.
Mass scaling follows from~\eqref{eq:C-props}.
\end{proof}

\paragraph{Reduction to a cyclic and separating representation.}
To prove the uniform final state-distance bound, it suffices to work in a representation where $\calM$ contains all device effects and $\calE = \calM'$ admits a common cyclic and separating unit vector as in Lemma~\ref{lem:realization}.
For a fixed protocol size, finitely many self-adjoint contractions in the GNS image bicommutant of Eve's algebra test the final predual norms within any prescribed tolerance.
The closed span of all words in these testers and the finitely many device effects acting on the GNS unit vector $\Omega$ is separable and reduces all these operators.
On this subspace let $\calR$ be the double commutant of the device effects. We represent it diagonally on countably many copies of the subspace.
The diagonal algebra is itself a double commutant. Commutation with the scalar matrix units between copies forces diagonality with identical entries, and commutation with diagonal copies of $\calR'$ forces those entries to lie in $\calR$.
We place the original vector in the first copy and add arbitrarily small nonzero weights along a dense sequence of unit vectors in the remaining copies.
After normalization this vector separates the diagonal algebra.
Its cyclic subspace $p\calH$ has projection $p$ in the commutant. We restrict the algebra to this subspace.
The restriction remains a double commutant: on $p\calH$ the commutant is $p\calR'p$ (by extension by zero), and any operator~$T$ on $p\calH$ commuting with $p\calR'p$ extends to $\overline{\calR' p\calH}$ via $\sum_i b_i u_i \mapsto \sum_i b_i T u_i$ ($b_i \in \calR', u_i \in p\calH$).
Because the positive block matrix $(p b_i^* b_j p)_{i,j}$ commutes with the diagonal operator $\mathrm{diag}(T)$ and its adjoint, taking its square root shows that the extension has norm at most $\|T\|$; extending by zero on the orthogonal complement places it in $\calR'' = \calR$.
Each chosen tester $c$ compresses to a contraction $pcp$ in the new commutant. Since the perturbed vector $\psi$ belongs to $p\calH$ and $p$ commutes with each device factor $D$, we have $\langle\psi,Dpcp\psi\rangle=\langle\psi,Dc\psi\rangle$. Only these linear tests are needed. Compression need not preserve products of testers.
Letting the vector perturbation and tester tolerance tend to zero recovers the original norm bound.
This reduction is used solely for the final norm comparison and involves no finite-dimensional or hyperfinite approximation of the algebras.

\begin{remark}[Realization with purely Type-III side algebras]\label{rem:type3-witness}
A finite-dimensional side algebra splits into matrix blocks with laboratory multiplicities, since central projections reduce the commuting laboratory operators. Amplify each block separately, retaining its multiplicity space. This preserves all probabilities and the chosen finite tests. A direct sum need not be a factor. For a Type-III factor example take a single matrix block and a Type-III factor $\calT$, since $M_d(\calT)$ has the same center as $\calT$.
Replace a $d$-dimensional side block by $M_d(\calT)$ acting on $d$ copies of the Hilbert space of any nonzero Type-III von Neumann algebra $\calT$, multiplying every finite amplitude by a common unit vector of $\calT$'s space and letting the laboratory operators act by scalar entries across the $\calT$-space.
On the side block the commutant of $M_d(\calT)$ consists of diagonal copies of $\calT'$, so $M_d(\calT)$ is a double commutant (any separate laboratory multiplicity contributes its own operators to the commutant).
To see that every nonzero projection $P \in M_d(\calT)$ is infinite, choose an index $i \in [d]$ with $P E_{ii} \ne 0$ and take the polar decomposition $P E_{ii} = V|P E_{ii}|$.
Then $V^* V \le E_{ii}$ and $V V^* \le P$, so the adjoint $V^*$ carries $V V^*$ onto the nonzero projection $V^* V$ inside the diagonal Type-III corner $E_{ii} M_d(\calT) E_{ii} \cong \calT$, where it is equivalent to a proper subprojection.
Transporting this equivalence back by $V$ and extending by the identity on $P - V V^*$ proves that $P$ is infinite.
\end{remark}

\section{Sandwiched Interpolation and Privacy Amplification}\label{sec:interpolation}

The doubled law controls a quadratic norm, whereas secrecy is measured in the predual norm.
Averaging over the hash seed cancels the off-diagonal terms, which suffices for security.
For intermediate orders we follow Dupuis~\cite{Dup23}, replacing the finite-dimensional trace norm by the predual norm.

We interpolate between the predual and the symmetric Hilbert space of~\eqref{eq:B-and-C} without an auxiliary trace.
At a label of mass $q>0$ in an unnormalized classical reference the endpoint norms of $a$ are $|a|$ and $|a|/\sqrt q$.
The symmetric weight at $p=2$ agrees with~\eqref{eq:realization}. In particular, carrying the mass of a classical label through the norm calculation will let us retain the probability of selection in the security estimate.

Let $X_1$ be the space of normal functionals on $\calE$ with the predual norm $\|\cdot\|_1$, and let $X_2(\mu)$ be the space of normal functionals with norm $\|f\|_{2,\mu} = \calC_\mu(f)^{1/2}$ (a closed subspace of the Hilbert dual of the $B_\mu$-completion by~\eqref{eq:C-props} and completeness of $X_1$).
For $1 < p < 2$ and $\theta = 2 - 2/p \in (0, 1)$, define
\begin{equation}\label{eq:strip-norm}
  \|f\|_{p,\mu} = \inf_{F(\theta) = f}
  \max\Bigl\{\sup_{y \in \R} \|F(iy)\|_1,\; \sup_{y \in \R} \|F(1 + iy)\|_{2,\mu}\Bigr\},
\end{equation}
where the infimum runs over all functions $F$ on the closed strip $0 \le \RePart z \le 1$ that are bounded and continuous into $X_1$, analytic in the interior, and continuous and bounded in the indicated boundary spaces (infinite cost is allowed outside the support of~$\mu$).
The conditional sandwiched R\'enyi entropy of a classical string with normal entries $(f_i)$ relative to~$\mu$ is
\[
  H_p(X \mid \mu) = -\frac{p}{p - 1} \log_2 \|(f_i)\|_{p, \oplus_i \mu}.
\]
Appendix~\ref{app:kosaki} proves that on all dominated ensembles used in this paper, the norm~\eqref{eq:strip-norm} agrees exactly with Kosaki's symmetric complex interpolation norm $[X_1, j(\calE)]_{1 - 1/p}$.

For privacy amplification the seed is public. We therefore estimate the distance for the joint state of the hash output, the seed and the side information, retaining the mass of each classical branch.
In the next lemma and corollary $m$ counts hash output bits. Elsewhere in the protocol it denotes the size of the setting alphabet.

\begin{lemma}[Interpolation and unsmoothed privacy amplification]\label{lem:hash}
For every $f \in X_2(\mu)$ and $1 < p < 2$ ($\theta = 2 - 2/p$),
\[
  \|f\|_{p,\mu} \le \|f\|_1^{1-\theta}\, \|f\|_{2,\mu}^\theta.
\]
Moreover, for an $h$-bit source of normal functionals $(f_i)_{i \in \F_2^h}$ with classical side labels included in a reference~$\mu$ of total mass at most~$1$, let $G \in \F_2^{m \times h}$ be an independent uniform binary matrix.
Then the expected predual distance of $Gi$ from uniform (jointly with $G$ and the side marginal) is at most
\begin{equation}\label{eq:hash-strip}
  \frac{1}{2}\, 2^{1 - \theta}\, 2^{m\theta/2}\, \|(f_i)\|_{p, \oplus_i \mu}.
\end{equation}
\end{lemma}

\begin{proof}
For the first inequality, assume $f \ne 0$ and insert the strip function $F(z) = (\|f\|_1 / \|f\|_{2,\mu})^{z - \theta} f$ into~\eqref{eq:strip-norm}.
For~\eqref{eq:hash-strip}, consider the linear map sending $(f_i)$ to the family of differences $\Delta_{G, j} = 2^{-mh} \sum_i (\one_{Gi = j} - 2^{-m}) f_i$ indexed by $(G, j)$.
On the $X_1$ boundary, the triangle inequality bounds the operator norm of this map into $X_1$ by~$2$.
On the $X_2(\oplus_i \mu)$ boundary, expanding the squared Hilbert dual norm gives
\begin{equation}\label{eq:l2-hash-exact}
  \E_G \sum_{j \in \F_2^m} \Bigl\|\sum_{i} (\one_{Gi = j} - 2^{-m}) f_i\Bigr\|_{2,\mu}^2
  = (1 - 2^{-m}) \sum_i \|f_i\|_{2,\mu}^2,
\end{equation}
because for $i \ne i'$ the cross coefficient $\Pr_G[G(i - i') = 0] - 2^{-m}$ vanishes (fix all columns of~$G$ except one where $i - i'$ is nonzero).
Applying~\eqref{eq:C-props} together with scalar Cauchy--Schwarz over outputs $j$ and seeds $G$ (recalling $\mu(1) \le 1$) bounds the operator norm from $X_2(\oplus_i \mu)$ into $X_1$ by $2^{m/2}$.
For any admissible strip function $F(z)$ with $F(\theta) = (f_i)$ and any norm-one output tester, divide the resulting scalar analytic function by $2^{1 - z} 2^{m z / 2}$.
A bounded analytic scalar function on the strip with modulus at most~$1$ on both boundaries has modulus at most~$1$ throughout: multiply by $e^{\varepsilon(z^2 - 1)}$, apply the maximum principle on a sufficiently tall rectangle (a nonconstant interior Taylor expansion always increases the modulus in some direction), and send $\varepsilon \downarrow 0$.
Taking the infimum over~$F$ and multiplying by $1/2$ for state distance yields~\eqref{eq:hash-strip}.
\end{proof}

\begin{corollary}[Direct Hilbert $L^2$ endpoint hashing]\label{cor:l2-endpoint}
Under the hypotheses of Lemma~\ref{lem:hash}, the expected predual distance of $Gi$ from uniform (jointly with $G$ and the side marginal) satisfies the direct quadratic bound
\begin{equation}\label{eq:hash-l2}
  \eta_2 \le \frac{1}{2}\, 2^{m/2} \Bigl(\sum_{i \in \F_2^h} \calC_\mu(f_i)\Bigr)^{1/2}.
\end{equation}
In particular, if $m = 3h/4$ and $\sum_i \calC_\mu(f_i) \le 2^{-63h/64}$ (as in~\eqref{eq:masked-cost} below), then
\[
  \eta_2 \le \frac{1}{2}\, 2^{3h/8}\, 2^{-63h/128} = \frac{1}{2}\, 2^{-15h/128}.
\]
\end{corollary}

\begin{proof}
The boundary calculation for $X_2(\oplus_i\mu)\to X_1$ in~\eqref{eq:l2-hash-exact}, proved in Lemma~\ref{lem:hash}, gives the quadratic estimate before interpolation. Inequality~\eqref{eq:C-props} and Cauchy--Schwarz over outputs and seeds give the norm bound. The factor $1/2$ converts it to state distance.
Neither complex strip interpolation nor Appendix~\ref{app:kosaki} is invoked.
\end{proof}

At $h=2^{24}$ the direct estimate in Section~\ref{sec:secrecy} gives $\eta_2\le 2^{-1{,}966{,}081}$.

\section{A Directional Four-Laboratory Bell Certificate}\label{sec:four-party}

The test constrains correlations within each Alice--Bob pair, while the quadratic cost involves correlations between the pairs.
A CHSH inequality with one shared laboratory relates the two.

For binary-input, binary-output self-adjoint contractions $A_0, A_1$ and $B_0, B_1$ in commuting laboratories, write
\[
  \mathcal{B}(A, B) = (A_0 + A_1) B_0 + (A_0 - A_1) B_1,\qquad
  S(A, B) = \frac{\mathcal{B}(A, B)}{2\sqrt{2}}.
\]
Because every expression below is multilinear with at most one operator per laboratory in each monomial, we may verify operator bounds on reflections ($A_i^2 = 1$).
Indeed, replace each self-adjoint contraction $A$ by the $2 \times 2$ block reflection
\[
  \begin{pmatrix} A & \sqrt{1 - A^2} \\ \sqrt{1 - A^2} & -A \end{pmatrix}
\]
acting on two copies of the Hilbert space, using one auxiliary copy index per laboratory and the same index for all choices within that laboratory.
Cross-laboratory commutation is preserved by Section~\ref{sec:calculus}, and compressing to the all-first-index subspace recovers the original multilinear expression using only a finite direct sum of copies of the original Hilbert space.

\subsection{The four-laboratory sum of squares}\label{sec:sos}

Consider two pairs of commuting laboratories $(A, B)$ and $(C, D)$.
The CHSH monogamy trade-off of Toner and Verstraete~\cite{TV06} has a symmetric sum-of-squares form for reflections.
Put $P_\pm = A_0 \pm A_1$, fix $\sigma \in \{-1, 1\}$ and $t > 0$, and set
\[
  H_1 = t P_+ B_0 + \sigma P_- C_1,\qquad
  H_2 = t P_- B_1 + \sigma P_+ C_0,\qquad
  \ell = \sqrt{2(1 + t^2)}.
\]
Because $A_0, A_1$ are reflections, $P_+ P_- + P_- P_+ = 0$ and $P_+^2 + P_-^2 = 4$, so the cross products coupling $B$ and $C$ in $H_1^2$ and $H_2^2$ cancel completely:
\[
  H_1^2 + H_2^2 = 4(1 + t^2),\qquad
  \sum_{i=1}^2 (\ell - H_i)^2 = 2\ell\bigl[2\ell - t\,\mathcal{B}(A, B) - \sigma\,\mathcal{B}(A, C)\bigr].
\]
Let $H'_1, H'_2$ be the same operators under the exchange $(A, B, C, D) \mapsto (C, D, A, B)$.
Because the CHSH coefficient matrix is symmetric, averaging the two orientations yields
\begin{equation}\label{eq:sos}
  \sqrt{1 + t^2} - \frac{t}{2}\bigl(S(A, B) + S(C, D)\bigr) - \sigma S(A, C)
  = \frac{\sum_{i=1}^2\bigl[(\ell - H_i)^2 + (\ell - H'_i)^2\bigr]}{8\sqrt{2}\,\ell}.
\end{equation}
Compressing~\eqref{eq:sos} proves nonnegativity of the left-hand side for arbitrary commuting self-adjoint contractions, which allows arbitrary local randomization of inputs and outputs in virtual tests.
The one-sided identity with arbitrary real coefficients $s, t$ in place of $\sigma, t$ uses $\ell = \sqrt{2(s^2 + t^2)}$ and gives $t S(A, B) + s S(A, C) \le \sqrt{t^2 + s^2}$ (with zero coefficients immediate).

\subsection{Rotating the test over orthonormal frames}\label{sec:rotate}

We want to preserve the internal CHSH averages while weighting the cross term by the scalar product of two independent spherical points.
For contractions $(A_x)_{x\in[m]}$, let $A^b(U)$ be the conditional average of $A_x$ over the signed permutation $g$ in~\eqref{eq:G} at $U\in S^2$. Its odd part is
\[
  A^o(U) = \frac{A^b(U) - A^b(-U)}{2}.
\]
We use this rule in all four laboratories.
Operationally, $A^o(U)$ draws a uniform sign $e\in\{-1,1\}$, queries~\eqref{eq:G} at $eU$ and multiplies the output by~$e$.
Thus $A^o(-U)=-A^o(U)$ even if the device gives unrelated outputs at antipodal directions.
Since $[m]$ is finite, all integrals below are scalar coefficient integrals over finitely many contractions.

A uniform orthonormal $2$-frame $(U,V)$ in $\R^3$ has $U\sim\lambda$ and, given $U$, a uniform $V$ on the unit circle orthogonal to $U$.
Appending the remaining unit normal with an independent uniform sign yields a probability measure on $O(3)$ that is invariant under left multiplication by any fixed orthogonal matrix (by the area and arc-length formulas).
Inversion yields a right-invariant measure; any left-invariant probability $\alpha$ and right-invariant probability $\beta$ on $O(3)$ coincide (integrating $f(yx)$ against $\beta(dy)\,\alpha(dx)$ in the two orders produces the two integrals of $f$).
Hence the frame law is right-invariant as well: it is preserved by every fixed two-column orthogonal transformation, and conditional on either vector, the orthogonal partner is uniform on its perpendicular circle.

For the first pair the virtual inputs are $U,V$ at $A$ and $(U+V)/\sqrt{2},(U-V)/\sqrt{2}$ at $B$. Let $I_{AB}$ be the expectation of $S(A^o,B^o)$.
For the second pair we choose the relative angle so that the squared cosine $s$ is uniform on $[0,1]$, independently of the frame.
Writing $c=\sqrt{s}$ and $f=\sqrt{1-s}$, we give $C$ the virtual inputs
\[
  W = cU + fV,\qquad Z = fU - cV,
\]
with $(W + Z)/\sqrt{2}, (W - Z)/\sqrt{2}$ for $D$.
The change of frame from $(U,V)$ to $(W,Z)$ is orthogonal. The new frame is therefore uniform too, so the second internal expectation is $I_{CD}$.

Absorbing the sole minus sign of $\mathcal{B}(A^o, C^o)$ by oddness of $C^o$, the four cross terms use the four direction pairs
\[
  (U, W),\qquad (V, W),\qquad (U, Z),\qquad (V, -Z).
\]
Their scalar products are $c, f, f, c$, respectively.
Because $s \sim \mathrm{Unif}[0, 1]$, both $c = \sqrt{s}$ and $f = \sqrt{1 - s}$ have density $2u$ on $[0, 1]$.
Moreover, conditional on that scalar product $u$, the first direction is uniform on $S^2$ and the second is uniform on the latitude circle at inner product~$u$ (for instance, in the fourth pair $-Z = cV - fU$, and right-invariance of the frame law treats positive and negative tangents identically).
Writing $G(u)$ for the expectation of $A^o(X) C^o(Y)$ at fixed $X \cdot Y = u$, oddness gives $G(-u) = -G(u)$.
Since independent uniform points $X, Y \sim \lambda$ have scalar-product density $1/2$ on $[-1, 1]$, each of the four cross terms has expectation
\[
  \int_0^1 2u\, G(u)\,du
  = 2 \iint_{S^2 \times S^2} (X \cdot Y)\, A^o(X) C^o(Y)\, d\lambda(X)\, d\lambda(Y).
\]
Inside the double integral, oddness of $X \cdot Y$ annihilates the even parts of $A^b$ and $C^b$ (flipping one point to its negative), so $A^o, C^o$ may be replaced by $A^b, C^b$.
Summing the four terms and dividing by $2\sqrt{2}$ yields the averaged cross score
\[
  2\sqrt{2} \iint_{S^2 \times S^2} (X \cdot Y)\, A^b(X) C^b(Y)\, d\lambda(X)\, d\lambda(Y)
  = 2\sqrt{2}\,\E\bigl[(X \cdot Y)\, A_x C_y\bigr],
\]
where the expectation expands the two conditional averages over independent signed permutations using the coupling~\eqref{eq:G}.
Replacing $X, Y$ in the dot product by their coupled rational grid axes $p_x, p_y$ changes the operator in norm by at most $2\sqrt{2} \cdot 2\kappa = 4\sqrt{2}\,\kappa$ by~\eqref{eq:G}, the triangle inequality, and contractivity, while leaving the setting labels $x, y$ independent and uniform on $[m]$.

\subsection{A score on the actual finite alphabet}\label{sec:score}

Number the four commuting laboratories $1, 2, 3, 4$ in two pairs $\{1, 2\}$ and $\{3, 4\}$, writing $i^*$ for the partner of~$i$.
For any real correlation table $E = (E_{xy})_{x,y \in [m]}$, the internal functional $I_{ij}(E)$ above takes the linear form $\sum_{x,y \in [m]} u_{xy} E_{xy}$ (with laboratory~$i$ assigned the frame $(U_0, U_1) = (U, V)$ and laboratory~$j$ assigned its bisectors $(V_0, V_1) = ((U + V)/\sqrt{2}, (U - V)/\sqrt{2})$).
Explicitly, with independent uniform signs $e, e' \in \{-1, 1\}$ and signed permutations $g, g'$, writing $x(g, X) = (g, \mathrm{cell}(g^{-1} X))$,
\[
  u_{xy} = \frac{1}{2\sqrt{2}} \sum_{r,s = 0}^1 (-1)^{rs}
  \E\bigl[e e'\,\one_{x(g, e U_r) = x}\,\one_{x(g', e' V_s) = y}\bigr].
\]
Summing the four signed probability distributions scaled by $1/(2\sqrt{2})$ gives $\sum_{x,y} |u_{xy}| \le \sqrt{2}$.

For one use with setting labels $x_1, \dots, x_4 \in [m]$ and output signs $o_1, \dots, o_4 \in \{-1, 1\}$, define
\[
  U_{ij} = m^2 u_{x_i x_j} o_i o_j,\qquad
  H_{il} = 3(p_{x_i} \cdot p_{x_l}) o_i o_l.
\]
For independent uniform labels, $\E[U_{ij}] = I_{ij}(E)$; for a full $N$-position word, its empirical average $\bar U_{ij}$ equals $I_{ij}(\bar T)$ evaluated on the empirical correlation table $\bar T_{xy}$ with the indicated order of parties. The indices in $T_{xy}$ specify a table entry. The unindexed $T$ below denotes a scalar Bell score.
Whenever the empirical correlation table of a pair satisfies
\begin{equation}\label{eq:table-ok}
  \bigl|\bar T_{xy} - v\, p_x \cdot p_y\bigr| \le \xi \qquad (\forall x, y \in [m]),
\end{equation}
either ordering of the pair obeys
\[
  \bar U_{ij} \ge v - \sqrt{2}(2\kappa + \xi).
\]
Indeed, for the ideal directions $U_r, V_s$, all four signed inner products $(-1)^{rs} U_r \cdot V_s$ equal $1/\sqrt{2}$, the random sign flips $e, e'$ cancel against the signed axes, replacing each ideal axis by its coupled grid vector costs at most $2\kappa v \le 2\kappa$ per term, and the empirical table deviation costs at most $\xi$, multiplied by $\sum |u_{xy}| \le \sqrt{2}$.

\begin{lemma}[Four-laboratory directional score]\label{lem:bell-score}
For $i \in \{1, 2\}$, $l \in \{3, 4\}$, and $\sigma \in \{-1, 1\}$, put
\[
  T = \frac{t}{2}\bigl(U_{i i^*} + U_{l l^*}\bigr) + \sigma \frac{2\sqrt{2}}{3} H_{il},\qquad
  B = \sqrt{1 + t^2} + 4\sqrt{2}\,\kappa,\qquad
  A_* = 2^{2 a_0 + 8}.
\]
For one use of four commuting laboratories with independent uniform inputs in $[m]$, we have $\E[T] \le B$ and pointwise $|T - B| \le A_*$ and $|T| \le A_*$.
Moreover, for any four $N$-position words satisfying~\eqref{eq:table-ok} on both pairs and $\bar T \le B + \gamma$ for all eight choices of $(i, l, \sigma)$, all four cross averages satisfy $|\bar H_{il}| \le r$.
\end{lemma}

\begin{proof}
In~\eqref{eq:sos} we place laboratories $i$ and $l$ in the shared slots and use the odd parts of the virtual tables. We average over the frame and rotation parameter~$s$ and replace the cross dot product by the coupled rational grid axes. Cross-laboratory commutation allows all unused outcomes to sum to the identity.
This gives $\E[T] \le B$.
Since $\sum |u_{xy}| \le \sqrt{2}$ and $|u_{xy}| \le \sqrt{2}$, we have $|T| \le t\sqrt{2}\,m^2 + 2\sqrt{2}$, while $B < 4$, so both $|T|$ and $|T - B|$ are strictly bounded by $A_* = 2^{2 a_0 + 8}$ (as $m < 2^{a_0}$ and $t \le 2$).
Under~\eqref{eq:table-ok} and $\bar T \le B + \gamma$ for both signs $\sigma = \pm 1$,
\[
  \frac{2\sqrt{2}}{3}|\bar H_{il}| \le B + \gamma - t\bigl[v - \sqrt{2}(2\kappa + \xi)\bigr].
\]
Because $L \ge 2^{3k}$ and $k \ge a_0$ from~\eqref{eq:P}--\eqref{eq:L}, we have $\xi = 1/(1000 kL) \le \gamma$, so the right-hand side is at most $(2\sqrt{2}/3) r_0 \le (2\sqrt{2}/3) r$.
The protocol checks only the rational correlation table. The angular coefficients $u_{xy}$ enter solely in the analysis.
\end{proof}

\section{Conditioning and Recovery of One Position}\label{sec:recovery}

The Bell bound assumes independent uniform inputs at one position.
Conditioning on a transcript can bias a setting and correlate it with other laboratories.
We control this loss on average over a random position by a domination bound on the full commutant.

Let $\calA_1,\dots,\calA_4$ be four commuting von Neumann algebras, which need not generate all operators.
In each $\calA_i$ a single POVM outputs a setting word in $[m]^N$ and a sign word in $\{-1,1\}^N$.
Write $E_{i, x}$ for the marginal effect of the full setting word $x \in [m]^N$, and let $\psi$ be the unit vector realizing the joint law.
Suppose that on each \emph{full commutant} $\calA_i'$ there exists a state $\rho_i$ such that
\begin{equation}\label{eq:domination}
  \langle \psi, E_{i, x} c \psi \rangle \le C_* m^{-N} \rho_i(c)
  \qquad (c \in \calA_i',\; c \ge 0,\; x \in [m]^N).
\end{equation}
The use of the full commutant matters because the positive test operator $c$ in~\eqref{eq:domination} may depend on the entire word~$x$.

\begin{lemma}[Recovery of one random position]\label{lem:one-pos}
Suppose $m_0 \in [1, N]$ is an integer and $C_* \le 2^{2 m_0}$, and set $\delta = 2\sqrt{24 m_0 / N}$.
Then for the uniform average over all $N$ positions, the expected value of every score~$T$ of Lemma~\ref{lem:bell-score} is at most $B + 16 m^4 A_* \sqrt{\delta}$.
\end{lemma}

\begin{proof}
Fix a laboratory~$i$, write $\varphi_x(c) = \langle \psi, E_{i, x} c \psi \rangle$ on $\calA_i'$, put $\varphi = \sum_x \varphi_x$, and denote by $\varphi_{j, a}$ the sum of $\varphi_x$ over words with $x_j = a$.
We first prove
\begin{equation}\label{eq:avg-uniform}
  \frac{1}{N} \sum_{j=1}^N \sum_{a \in [m]} \bigl\|\varphi_{j, a} - \varphi / m\bigr\| \le \delta.
\end{equation}
Choose self-adjoint contractions $c_{j, a} \in \calA_i'$ testing each summand within arbitrarily small error, and define $Z_x = \sum_{j=1}^N (c_{j, x_j} - m^{-1}\sum_{a \in [m]} c_{j, a}) \in \calA_i'$.
We claim that
\[
  \Bigl\| m^{-N} \sum_{x \in [m]^N} Z_x^{2 m_0} \Bigr\| \le (24 m_0 N)^{m_0}.
\]
Expanding $Z_x^{2 m_0}$ into index tuples $(j_1, \dots, j_{2 m_0}) \in [N]^{2 m_0}$, any tuple in which some index occurs only once averages to zero over uniform~$x$ without commuting any operators.
Surviving tuples use at most $m_0$ distinct indices, and their count is at most
\[
  \sum_{l=1}^{m_0} \binom{N}{l} l^{2 m_0} \le (6 m_0 N)^{m_0},
\]
using $l! \ge (l/e)^l$ from the exponential series, $e < 3$, $N^l l^{2 m_0 - l} \le N^{m_0} m_0^{m_0}$, and $m_0 \le 2^{m_0}$.
Each product has norm at most $2^{2 m_0}$, giving $(24 m_0 N)^{m_0}$.
For the direct-sum state $(\varphi_x)_x$, the supporting tangent inequality for the convex scalar function $s \mapsto s^{2 m_0}$ and the continuous functional calculus yield
\[
  \Bigl|\sum_x \varphi_x(Z_x)\Bigr|^{2 m_0}
  \le \sum_x \varphi_x(Z_x^{2 m_0})
  \le C_*\,\rho_i\!\Bigl(m^{-N} \sum_x Z_x^{2 m_0}\Bigr)
  \le C_* (24 m_0 N)^{m_0}.
\]
Expanding the scalar inside the absolute value gives $\sum_{j, a} (\varphi_{j, a} - \varphi/m)(c_{j, a})$.
Taking the $2 m_0$-th root, dividing by~$N$, and sending the tester tolerances to zero establishes~\eqref{eq:avg-uniform}.

Next we prove an elementary von Neumann substitute for local purification uniqueness: for any vectors $u, v$, von Neumann algebra $\calA$, and $\eta$ equal to the norm of the difference of their vector functionals on $\calA'$,
\begin{equation}\label{eq:purif}
  \inf_{\|D\| \le 1,\; D \in \calA} \|v - D u\| \le \sqrt{\eta}.
\end{equation}
Project~$v$ onto the closed convex set $\overline{\{D u : D \in \calA,\; \|D\| \le 1\}}$ to obtain~$w$, and set $r = v - w$.
Variation along segments gives $\RePart \langle r, w \rangle = \sup_D \RePart \langle r, D u \rangle \ge 0$.
Choose contractions $D_n \in \calA$ with $D_n u \to w$, and let $P \in \calA'$ be the projection onto $\overline{\calA r}$.
For any contraction $B \in \calA$ and $0 < e_0 < 1$, the operator
\[
  \sqrt{1 - e_0^2}\, D_n + e_0 B(1 - D_n^* D_n)
\]
is a contraction (by scalar Cauchy--Schwarz on vector norms and $(1 - D_n^* D_n)^2 \le 1 - D_n^* D_n$).
Choosing the phase of~$B$ separately for each~$n$ so that $\langle r, B(1 - D_n^* D_n) u \rangle \ge 0$, maximality of~$w$ gives
\[
  \limsup_{n \to \infty} \bigl|\langle r, B(1 - D_n^* D_n) u \rangle\bigr|
  \le \frac{1 - \sqrt{1 - e_0^2}}{e_0}\,\RePart \langle r, w \rangle.
\]
Letting $e_0 \downarrow 0$ shows that $P(1 - D_n^* D_n) u \to 0$ weakly by density of $\calA r$ in $P\calH$.
Since $P$ commutes with $D_n$,
\[
  \|P u\|^2 - \|P w\|^2 = \lim_{n \to \infty} \langle P u, P(1 - D_n^* D_n) u \rangle = 0.
\]
Because $P r = r$, testing the functional difference at $P \in \calA'$ gives $\eta \ge \|P v\|^2 - \|P u\|^2 = \|P v\|^2 - \|P w\|^2 \ge \|r\|^2$, proving~\eqref{eq:purif}.

At position~$j$, write $E_{i, a}^{(j)}$ for the setting effect and $F_{i, a, b}^{(j)}$ for the joint effect with sign $b \in \{-1, 1\}$.
Represent $F = \sqrt{E}\, Q_b \sqrt{E}$ with a POVM $(Q_b)$ in $\calA_i$: the form $\langle x, F y \rangle$ is bounded by $\|\sqrt{E}\, x\|\|\sqrt{E}\, y\|$, inducing positive contractions on $\overline{\ran \sqrt{E}}$ summing to the identity there, extended by a fair coin on $\ker \sqrt{E}$ (invariant under commutant unitaries, hence in $\calA_i$).
Let $\eta_{i,j,a}$ denote the norm summand of~\eqref{eq:avg-uniform} for laboratory~$i$. Given $\epsilon>0$, apply~\eqref{eq:purif} with $u=\psi/\sqrt m$ and $v=\sqrt{E_{i,a}^{(j)}}\psi$. For each fixed $j$ choose contractions $D_{i,a}\in\calA_i$ with $\|v-D_{i,a}u\|\le\sqrt{\eta_{i,j,a}}+\epsilon$.
For any tuple of four settings, compare $\prod_i \sqrt{E_{i, a_i}^{(j)}}\psi$ with $\prod_i (D_{i, a_i}/\sqrt{m})\psi$: telescoping and cross-laboratory commutation bound the vector difference by the sum of the four individual errors.
Measuring the commuting $Q$'s yields an $\ell^1$ difference at most twice that sum (testing against a signed contraction built from the joint effects).
The approximating experiment has independent uniform settings and sub-POVMs $D_{i, a}^* Q_b D_{i, a}$; completing each sub-POVM by placing its missing positive effect on the first sign adds total mass at most the preceding $\ell^1$ error after summing over settings (since the true law has mass~$1$).
Averaging over $j$ and the setting, Jensen's inequality and~\eqref{eq:avg-uniform} bound each party's mean vector error by $\sqrt{\delta}+\epsilon$. The averaged $\ell^1$ error summed over setting tuples is at most $16m^4(\sqrt{\delta}+\epsilon)$. Let $\epsilon\downarrow0$ in the resulting score bound.
Since $|T| \le A_*$, Lemma~\ref{lem:bell-score} completes the proof.
\end{proof}
The tail estimate will require repeated conditioning. The following lemma tracks its effect on the domination constant.
\begin{lemma}[Reconditioning]\label{lem:recond}
Suppose each local word POVM is refined by nonnegative weights in $[0, 1]$ on its labels, summing to a local operator $Q_i \in \calA_i$.
Conditional on joint success with probability $p_0 > 0$, the normalized conditional law can be represented in the same four algebras with~\eqref{eq:domination} holding for $C_* / p_0$.
\end{lemma}

\begin{proof}
The joint success event has representing unit vector $\prod_{d=1}^4 \sqrt{Q_d}\,\psi / \sqrt{p_0}$. We normalize the restricted local effects on $\overline{\ran\sqrt{Q_i}}$ as in Lemma~\ref{lem:one-pos}, assigning an arbitrary distribution on $\ker\sqrt{Q_i}$.
Write $R = \prod_{d \ne i} \sqrt{Q_d}$, let $\widehat{E}_{i, x}$ be the restricted setting effect before normalization, and let $\widetilde{E}_{i, x}$ be its normalization so that $\sqrt{Q_i}\,\widetilde{E}_{i, x}\sqrt{Q_i} = \widehat{E}_{i, x}$.
Multiplying these identities across all four laboratories reproduces the exact conditional word law.
For any $c \ge 0$ in the full commutant $\calA_i'$, the operator $R c R$ remains positive in $\calA_i'$ (even if $c$ fails to commute with $R$), so
\[
  p_0^{-1} \langle \psi, \widehat{E}_{i, x} R c R \psi \rangle
  \le p_0^{-1} \langle \psi, E_{i, x} R c R \psi \rangle
  \le p_0^{-1} C_* m^{-N} \rho_i(R c R).
\]
Because $\rho_i(R^2) \le 1$, the functional $c \mapsto \rho_i(R c R)$ has mass at most~$1$ and can be augmented to a state on $\calA_i'$.
\end{proof}

\begin{lemma}[Exponential tail for all eight scores]\label{lem:tail}
At the lengths~\eqref{eq:L}, suppose~\eqref{eq:domination} holds with $C_* \le 2^{16 a_0 X}$.
Then the probability that any of the eight empirical score averages $\bar T$ of Lemma~\ref{lem:bell-score} exceeds $B + \gamma$ is at most $2^{-4096 X}$.
\end{lemma}

\begin{proof}
Fix one of the eight scores $T$ and define $Y_j = 1 + (T_j - B)/A_* \in [0, 2]$ at each position $j \in [N]$.
Put
\[
  n_0 = 2^{2 a_0 + d + 24} X,\qquad m_0 = 2^{a_0} n_0.
\]
Draw $n_0$ positions with replacement independently of the words; conditional on the words, the expected product of the sampled $Y$'s equals $\bar Y^{n_0}$.
For any fixed prefix of previous positions, the four setting-sign records there take at most $(2m)^{4 n_0} \le 2^{4(a_0 + 1) n_0}$ values.
Records individually lighter than $2^{-8 a_0 n_0}$ have combined probability at most $2^{4(a_0 + 1) n_0 - 8 a_0 n_0} \le 2^{-4 n_0}$.
On every heavier positive-mass record, restricting to that record is a local indicator filter in each laboratory, so Lemma~\ref{lem:recond} yields domination constant at most $2^{16 a_0 X + 8 a_0 n_0} \le 2^{2 m_0}$ (since $24 a_0 \le 2^{a_0 + 1}$ for $a_0 \ge 136$, and $m_0 \le N$).
In Lemma~\ref{lem:one-pos}, the score deviation obeys
\[
  16 m^4 A_* \sqrt{\delta}
  \le 2^{6 a_0 + 12} \Bigl(\frac{96 m_0}{N}\Bigr)^{1/4}
  \le 2^{(-3 a_0 + d + 79)/4} \le \frac{\gamma}{4},
\]
because $3 a_0 \ge 5 d + 71$.
Hence on every heavy record the conditional expectation of the next factor~$Y$ is at most $1 + \gamma/(4 A_*)$, while on light records the entire product up to that step is at most $2^{n_0}$.
Writing $b_j$ for the expected product of the first $j$ sampled factors (averaging over previous positions as well), measurability of the earlier product gives
\[
  b_j \le \Bigl(1 + \frac{\gamma}{4 A_*}\Bigr) b_{j-1} + 2^{-3 n_0},
  \qquad b_{n_0} \le \Bigl(1 + \frac{\gamma}{4 A_*}\Bigr)^{n_0} \bigl(1 + n_0 2^{-3 n_0}\bigr).
\]
Dividing by $(1 + \gamma/A_*)^{n_0}$ bounds $\Pr[\bar T > B + \gamma]$.
Integrating $1/(1 + u)$ gives $u/2 \le \ln(1 + u) \le u$ for $u \in [0, 1]$, so summing over all eight scores yields probability at most
\[
  16 \exp\!\Bigl(-\frac{n_0 \gamma}{4 A_*}\Bigr)
  = 16 \exp\bigl(-2^{18} X\bigr) \le 2^{-4096 X}.
\]
No independence across the original device outputs is used.
\end{proof}

\section{Filtered \texorpdfstring{T\kern.045em wo}{Two}-Copy Realization and Table Sampling}\label{sec:filtered}

After a suitable refinement, fixing the record outside the rows under study amounts to applying a local filter in each laboratory.
We need one doubled law for all payoffs left unspecified by that record.

In the cyclic and separating representation of Section~\ref{sec:forms}, let $\calA,\calB\subseteq\calM$ be the double commutants of Alice's and Bob's effects. Taking double commutants preserves commutation.
Including the independent uniform settings among the local outcomes gives word effects $P_x^a=m^{-N}P(a\mid x)\in\calA$ and $Q_y^d=m^{-N}Q(d\mid y)\in\calB$.

In the next lemma a score of a doubled word means its empirical mean over all $N$ positions.

\begin{lemma}[Filtered doubled law]\label{lem:filtered}
Fix two local filter functions $f_A(x, a), f_B(y, d) \in [0, 1]$.
Use $f_A f_B$ as a filter on the pair of full words, write $\nu$ for the resulting Eve functional, $p_0 = \nu(1) > 0$ for its mass, and $\nu[g]$ for the same functional weighted by a real function $g(x, a, y, d)$.
Then there exists a joint probability law on two pairs of word labels $(D_1, D_2)$ such that:
\begin{enumerate}
\item both marginals $D_1$ and $D_2$ equal the normalized filtered word law;
\item simultaneously for every real payoff function $g$,
\[
  \calC_\nu\bigl(\nu[g]\bigr) \le p_0\,\E\bigl[g(D_1) g(D_2)\bigr];
\]
\item whenever $p_0 \ge 2^{-16 a_0 X}$, the probability under the law of $(D_1, D_2)$ that any of the eight scores of Lemma~\ref{lem:bell-score} exceeds $B + \gamma$ is at most $2^{-4096 X}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose first that $f_A, f_B$ are strictly positive everywhere.
Set $F = \sum_{x, a} f_A(x, a) P_x^a \in \calA$ and $G = \sum_{y, d} f_B(y, d) Q_y^d \in \calB$; both are positive and invertible.
Because $\sqrt{FG} \in \calM$ is invertible, the unit vector $\psi = \sqrt{FG}\,\Omega / \sqrt{p_0}$ remains cyclic and separating for $\calM$.
Define normalized local POVMs $\widetilde{P}_x^a = F^{-1/2} f_A(x, a) P_x^a F^{-1/2} \in \calA$ and $\widetilde{Q}_y^d = G^{-1/2} f_B(y, d) Q_y^d G^{-1/2} \in \calB$, and set $D_g = \sum g(x, a, y, d)\,\widetilde{P}_x^a \widetilde{Q}_y^d \in \calM$.
Using only cross-laboratory commutation between $\calA$ and $\calB$ to move the $G$-factors past the $F$- and $P$-factors,
\[
  \sqrt{FG}\, D_g \sqrt{FG} = \sum g f_A f_B P_x^a Q_y^d,
  \qquad \nu[g](c) = p_0 \langle \psi, D_g c \psi \rangle.
\]
In particular, $\nu$ equals $p_0$ times the vector state of $\psi$ on $\calE$.
Lemma~\ref{lem:realization} (applied to the normalized POVM $(\widetilde{P}_x^a \widetilde{Q}_y^d)$) establishes Claims~1 and~2 with equality, using the four commuting algebras $\calA, \calB, J\calA J, J\calB J$ associated with $\psi$.
In the first laboratory, each normalized setting effect $\sum_a \widetilde{P}_x^a$ is bounded above by $m^{-N} F^{-1}$.
For any $c \ge 0$ in the full commutant $\calA'$,
\[
  \Bigl\langle \psi, \Bigl(\sum_a \widetilde{P}_x^a\Bigr) c \psi \Bigr\rangle
  \le m^{-N} \langle F^{-1/2}\psi, c F^{-1/2}\psi \rangle,
\]
and $\|F^{-1/2}\psi\|^2 = p_0^{-1} \langle \Omega, G \Omega \rangle \le p_0^{-1}$ because $G \le 1$.
Normalizing $F^{-1/2}\psi$ establishes~\eqref{eq:domination} with $C_* = 1/p_0$ for $\calA$; the same holds for $\calB$ and, via conjugation by~$J$, for $J\calA J$ and $J\calB J$.
When $p_0 \ge 2^{-16 a_0 X}$, Lemma~\ref{lem:tail} yields Claim~3.

For general filters in $[0, 1]$, replace $f_A, f_B$ by $(1 - \varepsilon) f_A + \varepsilon$ and $(1 - \varepsilon) f_B + \varepsilon$ ($\varepsilon \in (0, 1)$), which does not decrease the filter mass (preserving $p_0 \ge 2^{-16 a_0 X}$), and pass to a convergent subsequence of the finitely many joint probabilities as $\varepsilon \downarrow 0$ by compactness.
The limiting marginals and tail bound persist, and joint lower semicontinuity in Lemma~\ref{lem:form-props} gives Claim~2 simultaneously for every real~$g$ under the same limiting law.
Zero-mass terms can be discarded because their positive refinements vanish.
\end{proof}

The parties see only a sample of the table. To bound the chance that a deficient word passes, we use independence of the test draws conditional on the words.

\begin{lemma}[Table sampling]\label{lem:spot}
For $n$ independent real variables taking values in an interval of length $2 m^2$, the probability that their sample average deviates on a specified side of its mean by at least $u > 0$ is at most $\exp(-n u^2 / (2 m^4))$.
Consequently, for any whole-word strategy, the joint probability of passing Step~1 and violating~\eqref{eq:table-ok} on the full $N$-position word is at most
\[
  2 m^2 \exp\!\Bigl(-\frac{M \xi^2}{8 m^4}\Bigr).
\]
\end{lemma}

\begin{proof}
For a centered bounded variable in an interval of length $2 m^2$, the second derivative of the log moment generating function is the variance under exponential tilting, at most $m^4$ (comparing with squared distance to the interval midpoint). On any compact tilt interval the first two derivatives of the exponential integrand are uniformly bounded on the support, so differentiation under the expectation is valid.
Integrating twice from zero bounds the log moment generating function at parameter $s > 0$ by $m^4 s^2 / 2$; multiplying across $n$ independent draws and setting $s = u / m^4$ gives $\exp(-n u^2 / (2 m^4))$ (negating variables treats the opposite tail).
Conditional on the full words, the $M$ test positions are independent uniform draws; violating~\eqref{eq:table-ok} at some pair $(x, y)$ while passing Step~1 requires a test deviation of at least $\xi/2$ at that pair.
Summing both tails over all $m^2$ pairs proves the bound.
\end{proof}

\section{Selection with Support-Dependent Conditioning}\label{sec:selection}

We work with the original subnormalized masses of runs reaching Step~4. To separate selection from masking, we give Eve the selected error signs and temporarily set aside the corresponding public masks.
Let the public-and-auxiliary record $R$ comprise the test record, all sampled positions and public coordinates $j \in [3]$, all group success flags, all published group messages \emph{except} the mask vectors $(d_i)$ of the first $h$ successful groups, and the common error signs $z \in \{-1, 1\}$ of those $h$ selected groups (as auxiliary side labels).
Because neither the group success flags nor the common error signs $z$ depend on Alice's private coins~$u$, the identities of the first $h$ successful groups and their signs~$z$ are determined without using the selected~$u$'s.
Let $\alpha \in \{-1, 1\}^{hL}$ denote Alice's $hL$ processed row signs in the selected groups in order, write $\rho_{R, \alpha}$ for the corresponding subnormalized Eve functionals, and set $\mu_R = \sum_\alpha \rho_{R, \alpha}$.
For each subset $S \subseteq [hL]$ of selected row slots, define the Fourier coefficient
\[
  f_{R, S} = \sum_{\alpha \in \{-1, 1\}^{hL}} \Bigl(\prod_{i \in S} \alpha_i\Bigr) \rho_{R, \alpha}.
\]

\begin{theorem}[Joint quadratic Fourier estimate]\label{thm:fourier-cost}
Under~\eqref{eq:P} and~\eqref{eq:L},
\begin{equation}\label{eq:fourier-bound}
  \sum_R \sum_{S \subseteq [hL]} \calC_{\mu_R}(f_{R, S}) \le 2^{h/64}.
\end{equation}
\end{theorem}

\begin{proof}
The empty support $S = \emptyset$ contributes $\sum_R \calC_{\mu_R}(\mu_R) = \sum_R \mu_R(1) \le 1$ by Lemma~\ref{lem:form-props}.
For nonempty $S$, the record $R$ maps the selected slots in~$S$ to actual group indices and row indices.
Fix the set $I \subseteq [M]$ of groups hit by~$S$ (called \emph{active} groups), the nonempty set of \emph{marked} rows inside each $g \in I$, and their prescribed common error signs $(z_g)_{g \in I}$.
Write $u_0 = |I| \in [1, h]$ and $s = |S| \in [u_0, u_0 L]$.

\subsection{Removing and reinserting the marked rows}\label{sec:reinsert}

The marked rows carry the Fourier character. To average their contribution without conditioning their draws on selection, we first fix the sampled position lists outside them, including the test positions.
In an auxiliary experiment, declare every marked row to realize its prescribed error sign $z_g$ while leaving its $k$ positions, $k$ public coordinates, and private row signs absent.
We keep a record if Step~1 passes, every unmarked row of each active group has the prescribed sign $z_g$, at least $h$ groups succeed, and every active group is among the first $h$ successes.
All these conditions are determined completely outside the marked rows, including the case in which every row of an active group is marked.

For analysis only, refine the outside record by fixing the actual device labels and signs at all outside sampled positions, together with all outside public coordinates, outside processed row signs, outside noise signs, and all group masks~$u$.
For each fixed outside position list, the number of such refined records is at most
\[
  2^{2(a_0 + 1)(M + X) + 2 X + 3 M L + M} \le 2^{8 a_0 X}.
\]
Only the two processed row signs and noise sign are needed per outside row, and conditional on the full local words and public coordinates their probabilities factor across the two laboratories (repeated outside positions enforce equality of the raw outputs in the same laboratory; inconsistent records receive weight zero).
On each surviving refined outside record $\tau$, all acceptance and ordering decisions are deterministic, so its Eve functional $\nu_\tau$ and mass $p_0 = \nu_\tau(1)$ arise from a product filter as in Lemma~\ref{lem:filtered} (absorbing independent coin and public coordinate weights into one laboratory's filter), with $\sum_\tau \nu_\tau(1) \le 1$.
Neither the outside filters nor their doubled laws depend on the marked position indices or public coordinates. This allows us to average over those draws with the law held fixed.

We now restore the $k$ position indices and $k$ public coordinates $j_1,\dots,j_k\in[3]$ of one marked row.
Conditional on the full device words, write
\[
  P_1 = \prod_{b=1}^k o_{1, b}\, p_{x_{1, b}, j_b},\qquad
  P_2 = \prod_{b=1}^k o_{2, b}\, p_{x_{2, b}, j_b}
\]
for the means of Alice's and Bob's independent processed row signs $A_i, B_i$ (subscripts $1, 2$ denote Alice and Bob; $b$ indexes the $k$ occurrences, using fresh private coins even on repeated positions).
For the prescribed error sign $z \in \{-1, 1\}$, multiplying the error-sign indicator $(1 + z A_i B_i F_i)/2$ first by~$1$ and then by~$A_i$ (using $A_i^2 = 1$ \emph{before} taking expectations over the private coins) gives the missing mass factor and signed factor
\begin{equation}\label{eq:row-insert}
  g_z = \frac{1}{2}\Bigl(1 + \frac{z}{2} P_1 P_2\Bigr) \ge \frac{1}{4},\qquad
  h_z = \frac{1}{2}\Bigl(P_1 + \frac{z}{2} P_2\Bigr).
\end{equation}

Fix a completed record $R$ and support $S$, and suppress the uniform probabilities of all sample lists and of the marked public coordinates.
Writing $\calT(R)$ for the set of compatible surviving refined outside records,
\begin{equation}\label{eq:reconstruct}
  \mu_R = \sum_{\tau \in \calT(R)} \nu_\tau\!\Bigl[\prod_{i \in S} g_{z(i)}\Bigr],\qquad
  f_{R, S} = \sum_{\tau \in \calT(R)} \nu_\tau\!\Bigl[\prod_{i \in S} h_{z(i)}\Bigr],
\end{equation}
where $z(i)$ is the prescribed sign in the active group containing row~$i$.
Indeed, conditional on the full words the omitted row coins are independent across rows, Alice's selected masks are summed out, and no unselected message depends on a marked row once the success flags are fixed; conversely, each surviving outside record $\tau$ together with the inserted marked indices and coordinates uniquely determines the completed label $R$ and hence the slot correspondence for~$S$, so no extra multiplicity arises for other selected groups.
Because multiplying both arguments of $\calC_\mu(f)$ by a common scalar multiplies the cost by that scalar (Lemma~\ref{lem:form-props}), the suppressed probabilities of the position lists and marked coordinates are averaged exactly once.

Applying subadditivity and positive-order monotonicity of Lemma~\ref{lem:form-props} to~\eqref{eq:reconstruct}, and using $g_{z(i)} \ge 1/4$ from~\eqref{eq:row-insert}, each compatible outside record $\tau$ contributes at most
\begin{equation}\label{eq:refined-cost}
  4^s\,\calC_{\nu_\tau}\!\Bigl(\nu_\tau\!\Bigl[\prod_{i \in S} h_{z(i)}\Bigr]\Bigr).
\end{equation}
The refinement depends on the support~$S$, whereas the left-hand side of~\eqref{eq:fourier-bound} uses the \emph{same} actual reference $\mu_R$ for all supports~$S$.

\subsection{Averaging the signed terms}\label{sec:signed-avg}

Lemma~\ref{lem:filtered} supplies a doubled law for each outside record $\tau$.
Call a doubled word \emph{good} if both pairs satisfy~\eqref{eq:table-ok} and all eight score averages of Lemma~\ref{lem:bell-score} are at most $B + \gamma$.
For the second pair define $P_3, P_4$ identically to $P_1, P_2$ at the \emph{same} marked public indices and coordinates.
Conditional on a fixed doubled word, for every $l \in \{1, 2\}$ and $n \in \{3, 4\}$,
\begin{equation}\label{eq:doubled-avg}
  \E_{\text{indices, coordinates}}\bigl[P_l P_n\bigr]
  = \Bigl(\frac{1}{N} \sum_{b=1}^N \frac{p_{x_{l, b}} \cdot p_{x_{n, b}}}{3}\, o_{l, b} o_{n, b}\Bigr)^k
  = \Bigl(\frac{\bar H_{ln}}{9}\Bigr)^k,
\end{equation}
obtained by averaging first over the three coordinates $j \in [3]$, then over the uniform position $b \in [N]$, and multiplying across the $k$ independent draws.
No independence across positions of the device outputs is used in~\eqref{eq:doubled-avg}.

Multiplying the two copies of $h_z$ from~\eqref{eq:row-insert} together with the factor~$4$ from~\eqref{eq:refined-cost} and averaging over one marked row's indices and coordinates yields
\[
  \Bigl(\frac{\bar H_{13}}{9}\Bigr)^k
  + \frac{z}{2}\Bigl(\frac{\bar H_{14}}{9}\Bigr)^k
  + \frac{z}{2}\Bigl(\frac{\bar H_{23}}{9}\Bigr)^k
  + \frac{1}{4}\Bigl(\frac{\bar H_{24}}{9}\Bigr)^k.
\]
Taking the absolute value \emph{after} averaging, Lemma~\ref{lem:bell-score} bounds this expression on every good doubled word by
\begin{equation}\label{eq:per-row}
  \frac{9}{4}\Bigl(\frac{r}{9}\Bigr)^k = w\,\frac{9}{2}\Bigl(\frac{r}{9}\Bigr)^k,
\end{equation}
and on every arbitrary doubled word by $\frac{9}{4}(1/3)^k \le 1$.
Since marked draws are independent across rows given the fixed doubled word, Lemma~\ref{lem:filtered} bounds the averaged contribution of a record $\tau$ of mass $p_0$ by
\[
  p_0(1 - q_{\mathrm{bad}})\Bigl[w\,\frac{9}{2}\Bigl(\frac{r}{9}\Bigr)^k\Bigr]^s + p_0 q_{\mathrm{bad}},
\]
where $q_{\mathrm{bad}}$ is the exceptional probability under that record's single doubled law (valid simultaneously for all marked completions by Lemma~\ref{lem:filtered}, including completions whose indices overlap the outside position list).

\subsection{Summing over supports}\label{sec:support-sum}

For fixed active groups $I$, marked row supports, and prescribed signs $(z_g)_{g \in I}$, summing $p_0 q_{\mathrm{bad}}$ over all surviving outside records and averaging the outside position lists yields at most
\begin{equation}\label{eq:E-bad}
  E_{\mathrm{bad}} = 2^{-8 a_0 X} + 2^{-4096 X} + 4 m^2 \exp\!\Bigl(-\frac{M \xi^2}{8 m^4}\Bigr).
\end{equation}
There are at most $2^{8a_0X}$ records per outside list, so records of mass below $2^{-16a_0X}$ contribute at most the first term.
For heavier records the second term follows from Claim~3 of Lemma~\ref{lem:filtered}.
For either marginal, summing the mass times the conditional probability of violating~\eqref{eq:table-ok} over disjoint refined records gives at most the joint probability of passing Step~1 and violating~\eqref{eq:table-ok}.
Lemma~\ref{lem:spot} applied to each marginal gives the last term.

For the main term, retain only the first marginal condition~\eqref{eq:table-ok} when summing the good mass.
For any fixed pair of complete words, define the empirical processed mean
\[
  c = \frac{1}{N} \sum_{b=1}^N \frac{p_{x_b} \cdot p_{y_b}}{3}\, a_b b_{0, b}
    = \frac{1}{3 m^2} \sum_{x, y \in [m]} (p_x \cdot p_y)\,\bar T_{xy}.
\]
Because the average of $(p_x \cdot p_y)^2$ over independent uniform labels is $1/3$ by~\eqref{eq:G}, condition~\eqref{eq:table-ok} gives $|c - c_*| \le \xi/3 \le \xi$.
On this event, averaging $g_z$ in~\eqref{eq:row-insert} over positions and coordinates as in~\eqref{eq:doubled-avg}, each ordinary unmarked row realizes its prescribed sign $z$ with probability
\begin{equation}\label{eq:row-prob}
  p_z = w\Bigl(1 + \frac{z}{2} c^k\Bigr) \le w\Bigl(1 + \frac{5}{L}\Bigr),
  \qquad \frac{7.8}{L} \le c^k \le \frac{10}{L}.
\end{equation}
Indeed, $8 \le L c_*^k \le 9$, $1/c_* \le 13$, and $k\xi = 1/(1000 L)$; induction gives $(1 - u)^k \ge 1 - k u$ for $u \in [0, 1]$, and $(1 + u)^k \le e^{ku} \le 1 + 2ku$ for $0 \le ku \le 1/2$, whence $8(1 - 13/1000) > 7.8$ and $9(1 + 26/1000) < 10$.
Dropping the test and all constraints outside the active groups after keeping~\eqref{eq:table-ok}, the total averaged good mass is at most $[w(1 + 5/L)]^{L u_0 - s}$, since each unmarked row in an active group must take its prescribed sign and row draws are independent given the word.

Summing this unmarked-row bound times~\eqref{eq:per-row} per marked row over all nonempty row subsets inside one active group and over both prescribed signs $z = \pm 1$ produces the group factor $b\Lambda$, where
\begin{equation}\label{eq:Lambda}
\begin{aligned}
  \Lambda &= 2\biggl[\Bigl(1 + \frac{5}{L} + \frac{9}{2}\Bigl(\frac{r}{9}\Bigr)^k\Bigr)^L - \Bigl(1 + \frac{5}{L}\Bigr)^L\biggr] \\
  &\le 9 L\Bigl(\frac{r}{9}\Bigr)^k \exp\!\Bigl(5 + \frac{9}{2} L\Bigl(\frac{r}{9}\Bigr)^k\Bigr) \le 2^{-12}.
\end{aligned}
\end{equation}
Here we used $(a + u)^L - a^L \le L u (a + u)^{L-1}$, $L(r/9)^k \le 9(r/v)^k \le 2^{-25}$ from~\eqref{eq:P}, $e < 3$, and $9 \cdot 3^6 < 2^{13}$.
The reverse inequality $(a+u)^L-a^L\ge L a^{L-1}u$ gives $\Lambda\ge9L(r/9)^k\ge72(r/v)^k$.
Thus $r\ge v$ would force $\Lambda\ge72$ and prevent the upper estimate $\Lambda\le2^{-12}$.
Summing over all choices of $I \subseteq [M]$ (including the empty set) costs at most
\[
  (1 + b\Lambda)^M \le e^{M b \Lambda} = e^{2 h \Lambda} \le 2^{h/128},
\]
since $M b = 2h$ and $\ln 2 \ge 1/2$.

Finally, the total number of choices of active groups, nonempty marked row supports, and active signs is at most
\[
  \sum_{j=1}^h \binom{M}{j} 2^{(L+1) j}
  \le \Bigl(\frac{e M}{h}\Bigr)^h 2^{(L+1) h} \le 2^{4 L h},
\]
using $(h/M)^h \sum_{j=0}^h \binom{M}{j} \le (1 + h/M)^M \le e^h$, $M/h = 2^{L+1}$, $e < 4$, and $2L + 4 \le 4L$.
Moreover, we have the sampling inequality
\begin{equation*}\label{eq:S}
  \frac{M \xi^2}{128 m^4} \ge 64 D h,\qquad X \ge D h. \tag{S}
\end{equation*}
Indeed, $L \ge 2^{3k}$ and $k \le L$ give $D = kL \le L^2$, while induction from $L = 64$ using $(65/64)^8 < 2$ yields $2^L \ge L^8$; hence $2^L / D^3 \ge L^2 \ge 2^{6 a_0} \ge 4096 \cdot 10^6 m^4$, proving~\eqref{eq:S}.
Because $4 m^2 \le 2^{Dh}$ and $e > 2$, each of the three terms in~\eqref{eq:E-bad} is at most $2^{-32 D h}$, so multiplying by $2^{4 L h}$ keeps the entire exceptional contribution at most~$1$.
Combining the main and exceptional sums gives $2^{h/128} + 1 \le 2^{h/64}$ and proves~\eqref{eq:fourier-bound}.
\end{proof}

\section{Composable secrecy and correctness}\label{sec:secrecy}

Restoring the public masks translates the selected sign word. For each fixed record~$R$, Walsh--Fourier inversion in the dual Hilbert space of~\eqref{eq:B-and-C} gives Parseval's identity
\[
  2^{hL} \sum_{\alpha \in \{-1, 1\}^{hL}} \calC_{\mu_R}(\rho_{R, \alpha})
  = \sum_{S \subseteq [hL]} \calC_{\mu_R}(f_{R, S}),
\]
because summing $\prod_{i \in S} \alpha_i \alpha'_i$ over $S \subseteq [hL]$ yields $\prod_j (1 + \alpha_j \alpha'_j)$, which equals $2^{hL}$ if $\alpha = \alpha'$ and~$0$ otherwise (finiteness of the right-hand side ensures all vectors lie in the Hilbert dual).
Conditional on~$R$, Alice's $h$ selected coins $u \in \{-1, 1\}^h$ are independent uniform signs; at public mask word $d \in \{-1, 1\}^{hL}$ and secret coin word~$u$, the Eve functional is $2^{-h} \rho_{R, d \cdot u}$ (where $u$ acts groupwise).
Define the reference $\mu_{R, d} = 2^{-hL} \mu_R$, whose total mass across all $(R, d)$ is at most~$1$.
Since $d \mapsto d \cdot u$ is bijective for each fixed~$u$, scaling in Lemma~\ref{lem:form-props} and Theorem~\ref{thm:fourier-cost} yield
\begin{equation}\label{eq:masked-cost}
  \sum_{R, d, u} \calC_{\mu_{R, d}}\bigl(2^{-h} \rho_{R, d \cdot u}\bigr)
  = 2^{hL - h} \sum_{R, \alpha} \calC_{\mu_R}(\rho_{R, \alpha})
  = 2^{-h} \sum_{R, S} \calC_{\mu_R}(f_{R, S})
  \le 2^{-63 h / 64}.
\end{equation}

The three independent uniform binary matrices $P, J_0, K$ form a single matrix $G \in \F_2^{(3h/4) \times h}$ of $m_{\mathrm{out}} = 3h/4$ rows.
Applying the Hilbert $L^2$ endpoint hashing bound of Corollary~\ref{cor:l2-endpoint} directly to~\eqref{eq:masked-cost} shows that the joint output $(PV, J_0 V, KV)$ is within predual distance
\begin{equation}\label{eq:eta-l2}
  \eta_2 \le \frac{1}{2}\, 2^{3h/8}\, 2^{-63h/128} = \frac{1}{2}\, 2^{-15 h / 128}
\end{equation}
of uniform on the retained substate (jointly with $P, J_0, K, R, d$ and Eve's algebra).

For comparison, Lemma~\ref{lem:hash} gives the order-$p$ norm bound $2^{-63h\theta/128}$, or conditional sandwiched entropy at least $63h/64$ for $1<p<2$. One may mix each reference with an $\varepsilon$-fraction of a faithful unit-mass reference on the finite label space and side algebra. The cost grows by at most a factor $1/(1-\varepsilon)$, so we may let $\varepsilon\downarrow0$. At $p=1025/1024$ and $\theta=2/1025$,~\eqref{eq:hash-strip} gives $\eta_p\le 2^{-15h/(64\cdot1025)}$. The remainder of the proof uses only~\eqref{eq:eta-l2}.

To incorporate correctness and reconciliation, first modify Bob so that he aborts unless his syndrome decoder returns Alice's exact string~$V$.
Because his tentative decoding depends only on $P$, $PV$, and $V'$ (not on $J_0$), any wrong tentative candidate $\widehat{V} \ne V$ passes the independent verification check $J_0 \widehat{V} = J_0 V$ with probability $2^{-h/8}$, so this modification changes the final state by at most $2^{-h/8}$ in predual distance.
Next observe that whether the modified decoder outputs $V$ depends solely on the matrix $P$ and the auxiliary error vector $z$ included in~$R$: translating every candidate by $V$ transforms the event into $\{0\}$ being the unique element of $\ker P$ inside the Hamming ball of radius $h/32$ around the error string.
Hence the entire modified reconciliation and key-output map can be applied as post-processing to the uniform comparison state in~\eqref{eq:eta-l2} (copying the accepted key to Bob, releasing $PV$ and $J_0 V$, and discarding the auxiliary error signs~$z$).
On the uniform comparison side, the acceptance decision is a deterministic function of $P$ and $R$, independent of the uniform outputs $(PV, J_0 V, KV)$, so the resulting state $\chi$ is already ideal ($\mathcal{I}\chi = \chi$, where $\mathcal{I}$ replaces the two key registers on acceptance by agreeing uniform keys while leaving abort branches and the public-and-Eve marginal untouched).
Writing $\tau$ for the real protocol output and $\tau'$ for the modified output (including all early abort branches identically), we have $d(\tau, \tau') \le 2^{-h/8}$ and $d(\tau', \chi) \le \eta_2$ (or $\eta_p$).
By contractivity of $\mathcal{I}$ and the triangle inequality,
\[
  d(\tau, \mathcal{I}\tau) \le 2 d(\tau, \chi) \le 2 \eta_2 + 2 \cdot 2^{-h/8} \le 2^{-h/8192}
\]
(and likewise $2\eta_p + 2 \cdot 2^{-h/8} \le 2^{-h/8192}$, since $15/(64 \cdot 1025) > 1/8192 + 2/2^{24}$).
This proves the soundness claim of Theorem~\ref{thm:main-finite}.

\section{Honest Realization and Completeness}\label{sec:honest}

We now specialize to independent honest uses. At the target visibility the qubit table has independent uniform settings in $[m]$, zero single-party sign means, and correlation $\E[a b_0 \mid x, y] = v\, p_x \cdot p_y$, uniquely fixing the joint probabilities $(1 + a b_0 v\, p_x \cdot p_y)/4$ and giving equal-axis pre-processed disagreement probability $(1 - v)/2$.
To realize this table on two qubits, set for each unit vector $p = (p_1, p_2, p_3) \in S^2$,
\[
  D(p) = \begin{pmatrix} p_3 & p_1 - i p_2 \\ p_1 + i p_2 & -p_3 \end{pmatrix},
\]
which is self-adjoint with $D(p)^2 = |p|^2 I = I$.
On the four-dimensional space of two-bit arrays with the maximally entangled unit vector $\Phi^+$ (amplitudes $1/\sqrt{2}$ at $00, 11$ and $0$ elsewhere), let Alice act on the first qubit by $D(p_x)$ and Bob act on the second qubit by the entrywise complex conjugate $\overline{D(p_y)}$.
These actions commute, individual means vanish, and
\[
  \langle \Phi^+, D(p_x) \otimes \overline{D(p_y)}\,\Phi^+ \rangle
  = \frac{1}{2} \sum_{i, j} D(p_x)_{ij} \overline{D(p_y)_{ij}} = p_x \cdot p_y.
\]
Mixing with independent fair signs of weight $1 - v$ yields the exact depolarized table, and taking $N$ independent copies gives the honest product experiment (without constraining any adversarial strategy).

Allow the actual honest visibility $V_0$ to satisfy $|V_0 - v| \le \xi/8$, so that every expected statistic $\E[T_{xy}]$ lies within $\xi/8$ of $v\, p_x \cdot p_y$.
Applying Lemma~\ref{lem:spot} first to the $N$ independent honest positions and then to the $M$ independent test draws given the words (noting $N \ge M$), except with probability at most
\[
  4 m^2 \exp\!\Bigl(-\frac{M \xi^2}{128 m^4}\Bigr),
\]
the empirical full-word table differs from its expectation by at most $\xi/8$ per entry and the test table differs from the empirical table by at most $\xi/8$ per entry.
On the complementary event, both~\eqref{eq:table-ok} and the Step~1 test pass.

Conditional on such a word and its test record, the $M$ groups are independent.
By~\eqref{eq:row-prob}, each group has positive-sign success probability $p_+^L \ge b(1 + 3.9/L)^L \ge b$, while the ratio of negative to positive success probabilities obeys
\[
  \frac{p_-^L}{p_+^L}
  \le \Bigl(\frac{1 - 3.9/L}{1 + 3.9/L}\Bigr)^L \le e^{-7.8} \le 2^{-7},
\]
since $\frac{d}{du}\ln((1 - u)/(1 + u)) = -2/(1 - u^2) \le -2$.
Hence the conditional wrong-sign probability given group success is $p_-^L / (p_+^L + p_-^L) \le 2^{-7}$.

Let $S_0$ be the total number of successful groups; then
\[
  \Pr[S_0 < h] \le 2^h\,\E\bigl[2^{-S_0}\bigr] \le 2^h (1 - b/2)^M \le 2^h e^{-h} \le 2^{-h/4},
\]
because $M b = 2h$ and $e > 5/2 > 2^{5/4}$.
Conditional on the entire pattern of successful group locations, the common signs of those successes remain independent (the group probabilities factor), so the number $E_0$ of negative signs among the first $h$ successes satisfies
\[
  \Pr[E_0 > h/32] \le 2^{-h/32}\,\E\bigl[2^{E_0}\bigr]
  \le 2^{-h/32} (1 + 2^{-7})^h \le 2^{-h/32} e^{h/128} \le 2^{-h/64}.
\]
A Hamming ball of radius $h/32$ in $\F_2^h$ has cardinality at most $(32 e)^{h/32} \le 2^{h/4}$ (by the binomial bound of Section~\ref{sec:support-sum}).
Each competing nonzero difference string collides with zero under the independent uniform matrix $P \in \F_2^{(h/2) \times h}$ with probability $2^{-h/2}$, so a union bound limits syndrome ambiguity to at most $2^{-h/4}$, and when Bob recovers $\widehat{V} = V$ his $J_0$-verification automatically passes.
By~\eqref{eq:S}, the initial sampling failure term is at most $2^{-63 D h}$.
Summing all four terms yields total honest abort-or-disagreement probability at most $4 \cdot 2^{-h/64} \le 2^{-h/8192}$, completing the proof of Theorem~\ref{thm:main-finite}.

\section{Finite certificates and the open noise range}\label{sec:open-range}

\subsection{Exact certification of the seven finite instances}\label{sec:finite-arith}

For each certificate the comparison $r_0<r$ involves radicals, while the bound on $(r/v)^k$ involves only rationals. We check~\eqref{eq:P} without floating-point arithmetic.
Write $u = \sqrt{1 + t^2}$ and rewrite~\eqref{eq:param-defs} as
\[
  r_0 = \frac{3}{2\sqrt{2}}(u + \gamma - tv) + \frac{3}{2}\bigl(4\kappa + t(2\kappa + \gamma)\bigr),
\]
where the first numerator is strictly positive since $u > t \ge tv$.
We use two checks for each row of Table~\ref{tab:certificates}.
First, for each target $M_0$ in the seven certificates put $\Delta_0=M_0-\frac32(4\kappa+t(2\kappa+\gamma))$, $B=tv-\gamma$ and $A=1+t^2-B^2-\frac89\Delta_0^2$. All three are positive in these comparisons. Squaring twice thus gives $r_0<M_0$ exactly when $A^2<\frac{32}{9}B^2\Delta_0^2$.
Second, outward-rounded 64-digit integer square roots $\sqrt{x} \in [j, j + 1] \cdot 10^{-64}$ (where $j = \lfloor \sqrt{10^{128} x} \rfloor$) yield strict rational enclosures for~$r_0$.
Both methods agree on the strict brackets in Table~\ref{tab:brackets}.
For $r/v = a/b$ in lowest terms, $9(r/v)^k \le 2^{-j}$ is verified as the exact integer inequality $9 \cdot 2^j a^k \le b^k$ via repeated squaring. For $v = E/F$,
\[
  L = \left\lfloor \frac{8(9F)^k + E^k - 1}{E^k} \right\rfloor,
\]
and checking $2^{n-1} \le L < 2^n$ determines the exact binary length of $L$ without logarithms or rounding.

\begin{table}[H]
\centering
\footnotesize
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}rrrr@{}}
\toprule
Visibility $v$ & Strict lower bracket for $r_0$ & Strict upper bracket for $r_0$ & Saving $j$ in $9(r/v)^k \le 2^{-j}$ \\
\midrule
$0.770$ & $0.676751$ & $0.676752$ & $44$ \\
$0.760$ & $0.689350$ & $0.689351$ & $32$ \\
$0.750$ & $0.701563$ & $0.701564$ & $46$ \\
$0.744$ & $0.708714$ & $0.708715$ & $32$ \\
$0.740$ & $0.713410$ & $0.713411$ & $50$ \\
$0.730$ & $0.724908$ & $0.724909$ & $38$ \\
$0.728$ & $0.727167$ & $0.727168$ & $50$ \\
\bottomrule
\end{tabular}
\caption{Exact rational enclosures of $r_0$ and integer saving exponents $j \ge 25$ for the seven finite-key certificates of Table~\ref{tab:certificates}, independently checked by pure-rational radical elimination and 64-digit outward interval arithmetic.}
\label{tab:brackets}
\end{table}

\subsection{Strict open noise threshold}\label{sec:strict-threshold}
For an independent honest depolarizing source with $V_0 > 3/\sqrt{17}$, we first choose a rational target $3/\sqrt{17} < v < \min(V_0, 4/5)$ and fix its test tolerance. Bob's private sign change then brings $sV_0$ within that tolerance.
\begin{theorem}[Full real depolarizing QBER range]\label{thm:open-range}
For every real pre-processed depolarizing error rate
\[
  0 \le Q < Q_* = \frac{1 - 3/\sqrt{17}}{2} \in (0.13619656244550,\; 0.13619656244551),
\]
there exist fixed rational protocol parameters achieving strictly positive asymptotic key rate per device use and exponentially small acceptance-weighted composable error and honest abort probability in the number of uses~$N$.
\end{theorem}

\begin{proof}
For any rational visibility $v \in (3/\sqrt{17}, 4/5]$, the function $t \mapsto \sqrt{1 + t^2} - tv$ on $[0, \infty)$ has derivative $t/\sqrt{1 + t^2} - v$, increasing through zero at $t_* = v/\sqrt{1 - v^2} \le 4/3$, where its minimum equals $\sqrt{1 - v^2}$.
Setting grid errors to zero in~\eqref{eq:param-defs}, the strict crossing condition $r_0 < v$ becomes
\[
  \frac{3}{2\sqrt{2}}\sqrt{1 - v^2} < v
  \quad\Longleftrightarrow\quad 9(1 - v^2) < 8 v^2
  \quad\Longleftrightarrow\quad 17 v^2 > 9.
\]
By continuity, choose a rational $t \in (0, 2]$ sufficiently close to $t_*$, then an integer $d \ge 24$ sufficiently large so that $r_0 < v$, and then a rational $r \in (r_0, v)$.
Doubling $k$ starting from $a_0$ eventually satisfies $9(r/v)^k \le 2^{-25}$, establishing~\eqref{eq:P} and hence a positive asymptotic key rate at target visibility~$v$.
The improvement over the four-setting threshold is strict since $\sqrt{17} > 1 + 2\sqrt{2}$ (squaring gives $17 > 9 + 4\sqrt{2} \iff 64 > 32$).

Given any real $Q \in [0, Q_*)$, put $V_0 = 1 - 2Q > 3/\sqrt{17}$, select a rational $v \in (3/\sqrt{17}, \min(V_0, 4/5))$, and fix the corresponding protocol parameters from the preceding paragraph.
Choose a rational $s \in (0, 1]$ with $|s V_0 - v| \le \xi/8$ (e.g., by dyadic rounding of $v/V_0$).
After the invocation and before sampling or disclosing any test data, Bob privately multiplies each of his $N$ raw output signs independently by a fresh sign of mean~$s$, using the modified signs throughout.
The sign transition matrix on words is doubly stochastic. The resulting POVM is normalized, its effects are convex combinations of the original ones and all inter-laboratory commutations persist. The independent honest table now has effective visibility $sV_0$ within $\xi/8$ of the rational test target $v$, as allowed in Section~\ref{sec:honest}.
The fresh-use processed mean is $sV_0/9$. In the seven tabled cases $s=1$ and $V_0=v$.

At fixed parameters, $h = N / (2^{30 a_0 + 1} D\,2^L)$, giving constant rate $1/(16 \cdot 2^{30 a_0} D\,2^L) > 0$ and error exponent $1/(2^{30 a_0 + 14} D\,2^L) > 0$ per device use.
For any larger budget $N$, using the largest admissible multiple of~$32$ for $h$ leaves fewer than one increment unused, with relative rate loss vanishing as $N \to \infty$.
\end{proof}

\subsection{Scope and deterministic verification}\label{sec:scope-verifier}

In Theorems~\ref{thm:main-finite} and~\ref{thm:open-range}, $Q=(1-V_0)/2$ measures raw equal-axis disagreement.
After the optional sign change and directional processing the fresh-use mean is $sV_0/9$.
At the tabled $13.6\%$ this is $91/1125$, or about $45.956\%$ disagreement.
Soundness requires all $m^2$ entries of the Step~1 test. The scalar QBER alone does not suffice.

Only the honest analysis in Section~\ref{sec:honest} assumes independent device uses.
Soundness requires isolated laboratories, commuting von Neumann algebras, trusted private randomness and ideal authenticated classical discussion.
Communication and local computation are uncharged.
Key settings remain private except for overlap with the independent test sample, accounted for in~\eqref{eq:reconstruct}--\eqref{eq:doubled-avg}.
The lengths in~\eqref{eq:L} grow rapidly as $Q\uparrow Q_*$. We claim no polynomial bound in $(Q_*-Q)^{-1}$.

The companion program \texttt{verify.py} performs three kinds of deterministic checks.
\begin{itemize}
\item \emph{Polynomial identities.} After free-word reduction, each coefficient in~\eqref{eq:sos} has degree at most two in each variable, so a $3\times3$ grid of rational nodes suffices. The program also checks the cleared chart-distance identity, signed-permutation moments, the cubic meridian residual and both signs of the multi-affine insertion~\eqref{eq:row-insert} at the four corners.
\item \emph{Arithmetic with analytic inputs.} Given the spherical density and moments proved above, the program checks the angular coefficients and error budgets. It verifies the threshold equations in quadratic fields. For each row of Tables~\ref{tab:certificates} and~\ref{tab:brackets}, it checks the radical comparisons, outward intervals, integer savings, ceilings and lengths. The scalar estimates include both hashing exponents.
\item \emph{Finite examples.} Three sampled lists with a fixed test position give $5{,}760$ transcript/support pairs for three groups of two rows, $k=2$ and two retained groups. The counter checks cover remaining counts $0,1,2$. Inductively, for $r\ge2$, failure leaves $r$ unchanged and success leaves $r-1\ge1$, so the same selection rule applies at each step. Other examples cover small binary seeds, Parseval, $2\times2$ noncommuting forms, decoder translation on $\F_2^4$ and a rational $4\times4$ projected-block PSD example for~\eqref{eq:O9} using the bounds in~\eqref{eq:O6}.
\end{itemize}
Thus \emph{Angular density} in the output refers to arithmetic using the density, and \emph{all} to the specified finite enumerations. The operator, probability and interpolation arguments in Sections~\ref{sec:hilbert}\,--\,\ref{sec:obstruction} and Appendix~\ref{app:kosaki} are analytic.

\section{Exact Noise Threshold for CHSH Monogamy Relaxations}\label{sec:obstruction}

Could different settings or a mixture of parity degrees improve the comparison?
Under CHSH monogamy with product cross tables, one table bounds all local rules from below.
The linear part of its hemisphere kernel has precisely the coefficient from the rotated CHSH test.
The table need not be realizable by four physical laboratories.

For $1/\sqrt{2} \le v < 1$, put
\[
  s_v = \sqrt{1 - v^2},\qquad
  \rho_v = \frac{3\sqrt{2}}{4} s_v = \frac{3}{2\sqrt{2}}\sqrt{1 - v^2},\qquad
  Q_* = \frac{1 - 3/\sqrt{17}}{2}.
\]

\subsection{The CHSH monogamy relaxation and arbitrary Fourier degrees}\label{sec:relaxation}

Alice and Bob independently draw settings $x,y$ from two finite lists of unit axes in $S^2$ with arbitrary laws $p_A,p_B$.
Repeated axes retain distinct indices. In each copy the honest table $E_v$ has zero single means and correlation $v\,x\cdot y$, giving outcome probabilities $(1+abv\,x\cdot y)/4$.
On the disjoint union $\calI$ of the lists, $K_{ij}(x,y)$ denotes the cross correlation from laboratory $i$ in copy~$1$ to $j$ in copy~$2$, with $i,j\in\{A,B\}$ and zero single means.
The relaxation $\calR_v$ imposes two constraints.
\begin{enumerate}
\item The combined matrix $K$ on $\calI$ is real symmetric positive semidefinite with entries in $[-1, 1]$.
\item At either shared laboratory, choose any two virtual binary inputs, together with two virtual inputs at its own partner and two at any fixed laboratory in the opposite pair; letting $S_{\mathrm{int}}$ and $S_{\mathrm{cross}}$ denote the corresponding CHSH values divided by $2\sqrt{2}$ (allowing signs and permutations in the CHSH forms, with the same shared virtual inputs in both terms), require
\begin{equation*}\label{eq:O1}
  S_{\mathrm{int}}^2 + S_{\mathrm{cross}}^2 \le 1 \tag{O1}
\end{equation*}
in both orientations of the two copies. Here a virtual input permits local randomized choice of a setting and arbitrary binary post-processing of its output, with independent local randomization and common mixtures of tests allowed.
\end{enumerate}

By Cauchy--Schwarz,~\eqref{eq:O1} is equivalent to the linear bounds $t S_{\mathrm{int}}+u S_{\mathrm{cross}}\le\sqrt{t^2+u^2}$ of Section~\ref{sec:sos} for all real $t,u$.
Relabeling a shared input or flipping its output induces a signed permutation of the remote columns. Averaging orientations gives the scalar inequality corresponding to~\eqref{eq:sos}.
The positivity of $K$ models $\langle\omega,DJDJ\omega\rangle\ge0$ in Lemma~\ref{lem:realization}, though an empirical word need not satisfy this constraint.

For $n\ge1$ positions let the public label $r$ have a finite law with positive weights $\lambda_r$ summing to~$1$.
Arbitrary local functions $F_r(\boldsymbol{x},\boldsymbol{a}),G_r(\boldsymbol{y},\boldsymbol{b})\in[-1,1]$ of the full setting and outcome words encode private sign means or unnormalized report-weighted signs.
We compare the following quantities.
\begin{itemize}
\item $H_v(F, G) = \sum_r \lambda_r\,\E[F_r G_r]$ under the $n$-fold product of $E_v$ (including $p_A, p_B$);
\item $D_K^A(F) = \sum_r \lambda_r\,\E[F_r(\boldsymbol{x}, \boldsymbol{a}) F_r(\boldsymbol{x}', \boldsymbol{a}')]$ with independent input words from $p_A$ and conditional $n$-fold product of $(1 + a a' K_{AA}(x, x'))/4$, and analogously $D_K^B(G)$ and the mixed form $D_K^{AB}(F, G)$.
\end{itemize}
For the coordinate rule, the product of moments has the same form as in~\eqref{eq:doubled-avg}, but the source of the product is different.
There we fixed a doubled word and sampled positions with replacement, obtaining a power of an empirical moment.
Here the input words are independent, the conditional single means vanish and the cross tables are products over positions.
An empirical pair need not satisfy these assumptions. The local functions may still combine overlapping parities nonlinearly.
For each fixed input tuple, expand over outcome parities:
\[
  F_r(\boldsymbol{x}, \boldsymbol{a}) = \sum_{S \subseteq [n]} f_{r, S}(\boldsymbol{x}) \prod_{j \in S} a_j,
  \qquad f_{r, S}(\boldsymbol{x}) = 2^{-n} \sum_{\boldsymbol{a} \in \{-1, 1\}^n} F_r(\boldsymbol{x}, \boldsymbol{a}) \prod_{j \in S} a_j,
\]
and likewise $g_{r, S}(\boldsymbol{y})$ for Bob.
For any nonempty degree set $J \subseteq \{0, 1, \dots, n\}$, restrict to functions supported on $|S| \in J$ and define
\begin{equation*}\label{eq:O2}
  \mathcal{B}_{n, J}(v)
  = \inf_{H_v(F, G) \ne 0}
    \frac{\sup_{K \in \calR_v} \sqrt{D_K^A(F)\, D_K^B(G)}}{|H_v(F, G)|}, \tag{O2}
\end{equation*}
where the infimum ranges over all finite setting lists, input laws, public weights and admissible functions supported on~$J$. The numerator is the supremum of the geometric mean of the diagonal costs over a single common table $K$.

\begin{theorem}[All Fourier degrees]\label{thm:O1-all-deg}
For every $1/\sqrt{2} \le v < 1$, every $n \ge 1$, and every nonempty $J \subseteq \{0, 1, \dots, n\}$,
\begin{equation*}\label{eq:O3}
  \mathcal{B}_{n, J}(v) = \min_{j \in J} \Bigl(\frac{\rho_v}{v}\Bigr)^j. \tag{O3}
\end{equation*}
The same equality holds when the numerator in~\eqref{eq:O2} is replaced by
$\sup_{K \in \calR_v} \max\{D_K^A(F),$ $D_K^B(G),$ $|D_K^{AB}(F, G)|\}$,
and the infimum is already approached using uniform inputs on finite rational spherical grids.
For each pair of setting lists, the single table~\eqref{eq:O4} below certifies the lower bound simultaneously for every $n, J$ and all admissible local functions, with the estimates~\eqref{eq:O6} holding separately on every Fourier support.
\end{theorem}

\subsection{The simultaneous hemisphere certificate}\label{sec:hemi}
A random hemisphere assigns signs to all axes at once. Projection onto linear functions gives a factor $3/4$, which becomes $\rho_v$ after scaling to meet the CHSH constraint.
\begin{lemma}[Hemisphere kernel]\label{lem:O2-hemi}
Let $R \sim \lambda$ be uniform on $S^2$ and set $h_x(R) = \sgn(x \cdot R)$ (assigning $+1$ on the null equator).
Define the kernel and block table
\begin{equation*}\label{eq:O4}
  Z(x, y) = \E_R\bigl[h_x(R) h_y(R)\bigr],\qquad
  K_{AA} = K_{BB} = \sqrt{2}\, s_v\, Z,\qquad
  K_{AB} = K_{BA} = 0, \tag{O4}
\end{equation*}
with each diagonal block restricted to its own setting list.
Then $K \in \calR_v$.
Furthermore, for every finite collection of real weights $(b_x)$,
\begin{equation*}\label{eq:O5}
  \sum_{x, y} b_x b_y Z(x, y) \ge \frac{3}{4} \Bigl|\sum_x b_x x\Bigr|^2. \tag{O5}
\end{equation*}
\end{lemma}

Inequality~\eqref{eq:O5} is the dimension-three case of the classical arcsine-kernel inequality in the rank-constrained positive semidefinite Grothendieck problem of Bri\"et, de Oliveira Filho, and Vallentin~\cite[Section~4]{BOV10} (since $Z(x, y) = \frac{2}{\pi}\arcsin(x \cdot y)$ has first spherical-harmonic coefficient $3/4$ in $\R^3$); we give the short self-contained projection proof below.

\begin{proof}
Since $Z$ is the Gram matrix of unit vectors $h_x \in L^2(S^2, \lambda)$ and $\sqrt{2}\, s_v \le 1$ for $v \ge 1/\sqrt{2}$, the block matrix $K$ is symmetric positive semidefinite with entries in $[-1, 1]$.
For every deterministic sign assignment to two inputs per party, $|\mathcal{B}| = 2$ because exactly one of $a_0 + a_1$ and $a_0 - a_1$ is nonzero, so any normalized cross CHSH score on unaltered or sign-flipped outputs has magnitude at most $\sqrt{2}\, s_v \cdot 2 / (2\sqrt{2}) = s_v$.
Meanwhile, for unit vectors $x_0, x_1 \in S^2$, Cauchy--Schwarz gives $|x_0 + x_1| + |x_0 - x_1| \le \sqrt{2(|x_0 + x_1|^2 + |x_0 - x_1|^2)} = 2\sqrt{2}$, so the internal normalized CHSH score has magnitude at most~$v$, yielding $S_{\mathrm{int}}^2 + S_{\mathrm{cross}}^2 \le v^2 + s_v^2 = 1$.

For general binary post-processing, consider first deterministic maps (identity, negation, or constant $\pm 1$).
If at least one shared input is constant, both unnormalized CHSH magnitudes are at most~$2$: with exactly one constant shared input, each remote column has at most one nonzero term (as nonconstant outputs have zero mean); with both shared inputs constant, maximizing linearly over remote means in $[-1, 1]$ reduces to the deterministic CHSH bound~$2$.
Thus $S_{\mathrm{int}}^2 + S_{\mathrm{cross}}^2 \le 1/2 + 1/2 = 1$.
If both shared inputs are nonconstant, any constant remote input contributes zero to its column (identical to replacing it by the uniform mixture of a sign and its negative), preserving the bounds $v$ and $s_v$.
Any stochastic binary channel is a convex mixture of deterministic maps (drawing hypothetical outputs independently according to the channel laws), so drawing rules in advance for all inputs (with the shared rules common to both scores) yields a convex combination of points in the unit disk, proving~\eqref{eq:O1} by the triangle inequality.

For~\eqref{eq:O5}, sign and permutation invariance give $\E[R R^{\mathsf{T}}] = \frac{1}{3} I$, so the three functions $\sqrt{3}\, R_1, \sqrt{3}\, R_2, \sqrt{3}\, R_3$ are orthonormal in $L^2(S^2, \lambda)$.
By axial symmetry and uniformity of $x \cdot R$ on $[-1, 1]$ (Section~\ref{sec:grid}), $\E[R\, h_x(R)] = \frac{1}{2} x$.
Setting $f = \sum_x b_x h_x$, projecting $f$ onto $\mathrm{span}\{\sqrt{3}\, R_l : l \in [3]\}$ yields
\[
  \E[f^2] - 3\bigl|\E[R f]\bigr|^2 \ge 0,
\]
which rearranges directly to~\eqref{eq:O5}.
\end{proof}
Only matching Fourier supports contribute in a product table. Projecting separately at each occupied position produces one factor $\rho_v/v$ per occupied position.
\begin{lemma}[Many-position projection]\label{lem:O3-many}
For each public label $r$ and subset $S \subseteq [n]$, define a real array $U_{r, S}$ indexed by $l \in [3]^S$ via
\[
  U_{r, S}(l) = \E_{\boldsymbol{x}}\!\Bigl[f_{r, S}(\boldsymbol{x}) \prod_{j \in S} x_{j, l_j}\Bigr]
\]
(a single scalar when $S = \emptyset$), and define $V_{r, S}$ analogously from Bob's settings and coefficients $g_{r, S}$.
Then under the single table $K$ of~\eqref{eq:O4},
\begin{equation*}\label{eq:O6}
\begin{aligned}
  H_v(F, G) &= \sum_{r, S} \lambda_r v^{|S|} \langle U_{r, S}, V_{r, S} \rangle, \\
  D_K^A(F) &\ge \sum_{r, S} \lambda_r \rho_v^{|S|} \|U_{r, S}\|^2,
  \qquad D_K^B(G) \ge \sum_{r, S} \lambda_r \rho_v^{|S|} \|V_{r, S}\|^2.
\end{aligned} \tag{O6}
\end{equation*}
\end{lemma}

\begin{proof}
In the outcome-parity expansions, unequal supports vanish because the $n$ slots are independent with zero conditional single-sign means.
For equal supports, multiplying the correlations $v\, x_j \cdot y_j$ and expanding each dot product over its three components gives the identity for $H_v(F, G)$.
For Alice's quadratic cost under~\eqref{eq:O4}, the contribution of $(r, S)$ before weighting by $\lambda_r$ is exactly
\[
  (\sqrt{2}\, s_v)^{|S|} \E_{\boldsymbol{R}}\!\Biggl[\Bigl(\E_{\boldsymbol{x}}\!\Bigl[f_{r, S}(\boldsymbol{x}) \prod_{j \in S} h_{x_j}(R_j)\Bigr]\Bigr)^2\Biggr],
\]
with independent uniform sphere variables $R_j \sim \lambda$ ($j \in S$).
The functions $\prod_{j \in S} \sqrt{3}\, R_{j, l_j}$ ($l \in [3]^S$) are orthonormal in $L^2((S^2)^S)$, and by Lemma~\ref{lem:O2-hemi} the inner product of the bracket with the $l$-th basis function equals $(\sqrt{3}/2)^{|S|} U_{r, S}(l)$.
Bessel's inequality multiplies $(\sqrt{2}\, s_v)^{|S|}$ by $(3/4)^{|S|}$, producing $(\frac{3\sqrt{2}}{4} s_v)^{|S|} = \rho_v^{|S|}$ without ever factoring $f_{r, S}$ across positions.
The same calculation gives the bound for $D_K^B(G)$.
\end{proof}

\subsection{Sharpness and the finite-axis penalty}\label{sec:sharpness}

\begin{proof}[Proof of Theorem~\ref{thm:O1-all-deg}]
For the lower bound, every support degree $|S| \in J$ satisfies $\rho_v^{|S|} \ge v^{|S|} \min_{j \in J}(\rho_v / v)^j$.
Applying Cauchy--Schwarz to~\eqref{eq:O6} with weights $\lambda_r v^{|S|}$ yields
\[
  \sqrt{D_K^A(F)\, D_K^B(G)} \ge \min_{j \in J}\Bigl(\frac{\rho_v}{v}\Bigr)^j \bigl|H_v(F, G)\bigr|
\]
already at the single table~\eqref{eq:O4}, and $\max(D_K^A, D_K^B, |D_K^{AB}|) \ge \sqrt{D_K^A D_K^B}$.

For the matching upper bound, choose $j \in J$ minimizing $(\rho_v/v)^j$.
If $j = 0$, take $F = G = 1$.
Otherwise use the uniform rational spherical grid~\eqref{eq:G} at parameter~$d$, fix a subset $S \subseteq [n]$ of size~$j$, draw $r \in [3]^S$ uniformly, and set
\[
  F_r = \prod_{i \in S} a_i x_{i, r_i},\qquad G_r = \prod_{i \in S} b_i y_{i, r_i},
\]
which lie in $[-1, 1]$ and have pure support~$S$.
For each fixed coordinate $l \in [3]$,~\eqref{eq:G} gives
\[
  v\,\E_{x, y}\bigl[x_l y_l (x \cdot y)\bigr]
  = v \sum_{b=1}^3 \bigl(\E_x[x_l x_b]\bigr)^2 = \frac{v}{9},
\]
so $H_v(F, G) = (v/9)^j$.
For any $K \in \calR_v$ and any block $K_{ab}$, the averaged product-table cost equals $[\frac{1}{3}\E_{x, y}[(x \cdot y) K_{ab}(x, y)]]^j$.
Because~\eqref{eq:O1} implies the scalar version of~\eqref{eq:sos}, the frame averaging of Section~\ref{sec:rotate} applies verbatim to tables (needing no sampling error or finite-length tail) with internal mean at least $v - 2\sqrt{2}\,\kappa$ from~\eqref{eq:G}, giving for every $t > 0$
\begin{equation*}\label{eq:O7}
  \bigl|3\,\E[(x \cdot y) K_{ab}(x, y)]\bigr|
  \le \frac{3}{2\sqrt{2}}\bigl(\sqrt{1 + t^2} - tv + 4\sqrt{2}\,\kappa + 2\sqrt{2}\, t\kappa\bigr). \tag{O7}
\end{equation*}
Evaluating~\eqref{eq:O7} at $t = v/s_v < \infty$ yields $\rho_v + (6 + 3t)\kappa$, so all three costs $|D_K^A|, |D_K^B|, |D_K^{AB}|$ are bounded by $[(\rho_v + (6 + 3t)\kappa)/9]^j$.
Sending $d \to \infty$ ($\kappa = 2^{-d} \to 0$) at fixed~$j$ proves the upper bound for the infimum in~\eqref{eq:O3}.
\end{proof}

In Theorem~\ref{thm:O4-finite} alone, $\mathcal B_{n,J}(v)$ denotes the infimum in~\eqref{eq:O2} restricted to at most $m$ distinct axes per laboratory.

\begin{theorem}[Finite-axis penalty]\label{thm:O4-finite}
If each laboratory uses at most $m \ge 1$ distinct axes, define $\beta_m = 1 - (m + 1)^{-2}$.
Then the ratio~\eqref{eq:O2} satisfies
\begin{equation*}\label{eq:O8}
  \mathcal{B}_{n, J}(v) \ge \min_{j \in J} \Bigl(\frac{\rho_v}{v \beta_m}\Bigr)^j. \tag{O8}
\end{equation*}
In particular, no finite setting lists attain the infimum~\eqref{eq:O3} when $0 \notin J$.
For the $m$-label grid~\eqref{eq:G}, the supremum of the one-slot diagonal cost under coordinate processing (in units of $1/9$) lies in $[\rho_v / \beta_m,\; \rho_v + (6 + 3 v / s_v)\kappa]$.
\end{theorem}

\begin{proof}
Let $\calV = \mathrm{span}\{h_x\}$ for one list of at most $m$ axes.
Fix any unit vector $u \in S^2$ and parametrize $S^2$ by height $z = u \cdot R \in [-1, 1]$ and azimuth about~$u$ as in Section~\ref{sec:grid}; conditional on the azimuth, $z$ is uniform on $[-1, 1]$.
At fixed azimuth, each hemisphere sign takes the form $\sgn(a z + b\sqrt{1 - z^2})$, which has at most one transition on $(-1, 1)$ (apart from null points) because $z/\sqrt{1 - z^2}$ is strictly increasing.
Hence every $f \in \calV$ is piecewise constant on at most $m + 1$ intervals of this meridian.
On an interval $I$ of length~$l$, the minimum of $\int_I (\sqrt{3}\, z - c)^2\, dz/2$ over $c \in \R$ is attained at $c=\sqrt{3}\,\mathrm{mid}(I)$ and equals $l^3/8$.
Padding the interval lengths with zeros to $m + 1$ terms summing to~$2$, the supporting tangent of $l \mapsto l^3$ at $2/(m + 1)$ gives $\sum l^3 \ge 8/(m + 1)^2$.
Integrating over azimuth yields $\|\sqrt{3}\, u \cdot R - f\|_2^2 \ge (m + 1)^{-2}$ for every $f \in \calV$, so the orthogonal projection of the unit vector $\sqrt{3}\, u \cdot R$ onto $\calV$ has squared norm at most $\beta_m = 1 - (m + 1)^{-2}$.
Maximizing over~$u$ by Cauchy--Schwarz gives $3|\E[R f]|^2 \le \beta_m\,\E[f^2]$ for all $f \in \calV$.
Applying this contraction one coordinate at a time in the bracket of Lemma~\ref{lem:O3-many} (linearity preserves membership in $\calV$ in each remaining variable) replaces $\rho_v^{|S|}$ by $(\rho_v / \beta_m)^{|S|}$ in~\eqref{eq:O6}, proving~\eqref{eq:O8}.
The grid bracket follows from $U_l = e_l / 3$ and~\eqref{eq:O7}.
\end{proof}

We return to the unrestricted infimum over finite designs with $H_v(F,G)\ne0$. In the following comparison, strict gain means that the worst-case numerator in~\eqref{eq:O2} is smaller than $|H_v(F,G)|$. A degree set allowing strict gain must contain a positive degree.

\begin{corollary}[Exact strict comparison threshold]\label{cor:O5-strict}
For $0 < v < 1$, a quadratic cost strictly smaller than the absolute honest expression is achievable in the relaxation $\calR_v$ for some finite choice of measurements and processing rules if and only if $v > 3/\sqrt{17}$ (equivalently $Q < Q_* = (1 - 3/\sqrt{17})/2$).
On $v \in [1/\sqrt{2}, 1)$, the optimal ratio on pure degree $j \ge 1$ is exactly $(\rho_v / v)^j$.
\end{corollary}

\begin{proof}
For $v \ge 1/\sqrt{2}$, Theorem~\ref{thm:O1-all-deg} shows that the infimum for $J=\{0\}$ is~$1$, while $\rho_v < v \iff 9 < 17 v^2$. For any allowed positive degree the strict inequality gives a finite grid by~\eqref{eq:O7}. Conversely, strict gain with at most $m$ axes per laboratory requires $v > 3/\sqrt{9 + 8\beta_m^2}$ by~\eqref{eq:O8}.
For $v < 1/\sqrt{2}$, take scale~$1$ instead of $\sqrt{2}\, s_v$ in~\eqref{eq:O4}: then the nonconstant normalized internal and cross CHSH bounds are at most $v$ and $1/\sqrt{2}$ (satisfying $v^2 + 1/2 < 1$), constant cases remain unchanged, and the projection gives $3/4 > 1/\sqrt{2} > v$ in place of $\rho_v$, ruling out any strict gain. This argument below $1/\sqrt{2}$ gives no formula for the optimum.
\end{proof}

\subsection{Matrix form and signed branches}\label{sec:matrix-form}

\begin{theorem}[Simultaneous block matrix inequality]\label{thm:O6-matrix}
For $1/\sqrt{2} \le v < 1$, take any finite families $F^1, \dots, F^b$ and $G^1, \dots, G^e$ on the same inputs and public labels, supported on degrees in $J$.
Form the real symmetric Gram cost matrices $(D_A)_{ij} = D_K^A(F^i, F^j)$ and $(D_B)_{ij} = D_K^B(G^i, G^j)$ and the rectangular honest matrix $H_{ij} = H_v(F^i, G^j)$.
At the single table $K$ of~\eqref{eq:O4},
\begin{equation*}\label{eq:O9}
  \begin{pmatrix} D_A & c H \\ c H^{\mathsf{T}} & D_B \end{pmatrix} \succeq 0,
  \qquad c = \min_{j \in J} \Bigl(\frac{\rho_v}{v}\Bigr)^j. \tag{O9}
\end{equation*}
No larger universal constant $c$ holds, and for lists of size at most~$m$ the inequality strengthens to the constant of~\eqref{eq:O8}.
Moreover,~\eqref{eq:O9} survives arbitrary real recombinations on both sides, even chosen separately at each public label.
\end{theorem}

\begin{proof}
For any coefficient vectors $u \in \R^b$ and $w \in \R^e$, apply~\eqref{eq:O6} to the linear combinations $\sum_i u_i F^i$ and $\sum_j w_j G^j$ (rescaling to $[-1, 1]$ and undoing the scaling):
\[
  c\bigl|u^{\mathsf{T}} H w\bigr|
  \le \sqrt{(u^{\mathsf{T}} D_A u)(w^{\mathsf{T}} D_B w)}
  \le \frac{u^{\mathsf{T}} D_A u + w^{\mathsf{T}} D_B w}{2},
\]
which is equivalent to~\eqref{eq:O9}.
Labelwise recombination preserves membership in the degree set~$J$, and sharpness already follows from size-one families in Theorem~\ref{thm:O1-all-deg}.
\end{proof}

For the signed branches $F+z\eta G$ with $z=\pm1$ and $\eta\ge0$, the case $\eta=1/2$ recovers~\eqref{eq:row-insert} up to a factor $1/2$.
Writing $W_z = D_K^A(F) + \eta^2 D_K^B(G) + 2 z \eta D_K^{AB}(F, G)$, Theorem~\ref{thm:O6-matrix} gives at~\eqref{eq:O4}
\[
  \frac{W_+ + W_-}{2} \ge 2\eta c\,\bigl|H_v(F, G)\bigr|,
\]
even for overlapping parities. On positive degrees $D_K^{AB}=0$ at~\eqref{eq:O4}. For label-dependent strengths put $H_r=\E[F_rG_r]$ in the honest law and write $D_{K,r}$ for the costs conditional on $r$. Applying the block inequality with $G_r$ scaled by $\eta_r$ gives
\[
 W_z=\sum_r\lambda_r\bigl(D^A_{K,r}+\eta_r^2 D^B_{K,r}+2z\eta_r D^{AB}_{K,r}\bigr),
 \qquad
 \frac{W_++W_-}{2}\ge 2c\left|\sum_r\lambda_r\eta_r H_r\right|.
\]
For fixed strength and the coordinate rule on $j$ positions,~\eqref{eq:O7} bounds each branch by $(1 + \eta)^2[(\rho_v + (6 + 3 v / s_v)\kappa)/9]^j$ against honest signed contribution $\eta (v/9)^j$, so the exponential comparison is sharp for every fixed $\eta > 0$.
These bounds concern unnormalized report-weighted signs. They do not cover arbitrary normalization on a report match or give a general converse for physical commuting-operator strategies or two-way protocols.

\appendix
\theoremstyle{plain}
\newtheorem{appprop}{Proposition}[section]

\section{Checking the Sandwiched Norm Convention}\label{app:kosaki}

The security proof uses only the Hilbert endpoint. For the intermediate R\'enyi orders we identify the norm~\eqref{eq:strip-norm} on dominated data with Kosaki's symmetric interpolation norm~\cite{Kos84,Jen18}, without assuming a trace.
Using the faithful perturbation of Section~\ref{sec:secrecy}, it suffices to consider a finite direct sum of algebras with faithful vector references in cyclic and separating representations (absorbing positive masses as square roots into the representing vector).
Here $\calA$ denotes the von Neumann algebra carrying the functionals and $\omega$ its cyclic and separating vector.
We use the symmetric embedding with exponent $1/2$ on each side. In the convention of Jen\v{c}ov\'a~\cite{Jen18}, the algebra comes first and the parameter is $1/p$. Reversing the couple puts the predual first and gives $t=1-1/p$.
Set $X = \calA_*$, $H = X_2(\mu)$, and $Y = j(\calA)$ with norm $\|j(a)\|_Y = \|a\|$, where the symmetric embedding is
\[
  j(a)(b) = \langle \omega, (J a^* J) b \omega \rangle
  = \langle \Delta^{1/4} a^* \omega, \Delta^{1/4} b \omega \rangle.
\]
The second equality moves the half powers as in Lemma~\ref{lem:realization}, yielding a symmetric bilinear pairing (since $a \mapsto a^*$ corresponds to~$J$ on the quarter-power vectors).
In particular, $j$ is injective, $Y$ is dense in $H$ by Lemma~\ref{lem:realization}, and $\|j(a)\|_H^2 = j(a)(a^*) = B_\mu(a)$.
All spaces here are complex and duals act linearly.
The dual $X^*$ equals $\calA$: any bounded functional on $X$ evaluated on vector functionals $\langle u, (\cdot) v \rangle$ defines a bounded sesquilinear form and hence an operator commuting with all commutant unitaries, so lying in $\calA$, with equality extending by norm density.
Separation therefore makes $Y$ dense in $X$ (its annihilator vanishes).
Moreover, every functional $0 \le f \le c\mu$ belongs to $Y$: the form $f(a^* b)$ on $a\omega, b\omega$ defines a positive bounded operator of norm at most~$c$ invariant under left multiplication by algebra unitaries, hence in $\calA' = J\calA J$ by Lemma~\ref{lem:conj}.
This applies blockwise to all source entries in Section~\ref{sec:secrecy}, since each entry is bounded above by $2^{hL - h}\mu_{R, d}$.

For an unperturbed vector reference, let $p\in\calA$ project onto the closed span of the commutant orbit. Finite sums of vector functionals are represented diagonally on a finite direct sum.
Compression $c\mapsto pcp$ preserves $B_\mu$. It decreases both terms for any split $a+d=c$, and a corner split lifts by adding $c(1-p)$ to $a$ and $(1-p)cp$ to $d$ at zero seminorm cost.
Dominated functionals vanish off the corner by Cauchy--Schwarz. Compression and extension by precomposition contract both endpoints in~\eqref{eq:strip-norm}, preserving the infimum on $p\calA p$.
Density of the commutant orbit in $p\calH$ makes the vector separating for $p\calA p$.
Restriction to its cyclic subspace as in Section~\ref{sec:forms} is faithful and isometric.
The predual lift is isometric since restriction maps the unit ball onto that of the image.
Faithfulness gives the lifted vector functionals zero annihilator, so their span is dense. The lift has closed range and is therefore onto.

\begin{appprop}[Agreement with symmetric Kosaki interpolation]\label{prop:kosaki}
On $Y$, for every $0 < t \le 1/2$, the symmetric Kosaki complex interpolation norm $[X, Y]_t$ equals the strip norm $[X, H]_{2t}$ of~\eqref{eq:strip-norm} (reading $[X, H]_1$ as~$H$ at $t = 1/2$).
Hence $t = 1 - 1/p$ recovers precisely the order-$p$ norm~\eqref{eq:strip-norm}.
Equivalently, boundary functions may be required to vanish at infinity (multiplying by $\exp(\varepsilon(z - t)^2)$ fixes the value at~$t$ and costs at most $e^\varepsilon$).
\end{appprop}

\begin{proof}
The two strip norms use different right edges. In the first direction we estimate the Hilbert norm on the middle line of the wider strip. The reverse inequality requires the corresponding estimate for a family of dual functionals. We give the harmonic measure and regularization arguments used in both estimates.
For the strip $0 < \RePart z < 1$, harmonic averaging from $z = x + iy$ uses the harmonic measure densities on the two edges $j + is$ ($j \in \{0, 1\}$) given by
\begin{equation}\label{eq:poisson}
  P_{z, j}(s) = \frac{\sin(\pi x)}{2\bigl(\cosh(\pi(s - y)) - (-1)^j \cos(\pi x)\bigr)}.
\end{equation}
Indeed, $w = e^{i\pi z}$ maps the strip onto the upper half-plane and $w' \mapsto (w' - w)/(w' - \bar w)$ maps it to the unit disk sending $z \mapsto 0$; substituting $w' = (-1)^j e^{-\pi s}$ into the normalized boundary derivative $2\ImPart w / |w' - w|^2$ gives~\eqref{eq:poisson}.
The mean of a bounded analytic function continuous up to the finite edges equals its value at~$z$ (integrate its Taylor series on concentric circles of radius $r \uparrow 1$ in the disk, where at most two boundary points are exceptional), and its squared modulus is bounded by the mean of squared edge moduli by Cauchy--Schwarz.
The same holds for bounded harmonic functions by the circular mean identity (radius times radial derivative of the circular mean vanishes by the polar Laplace equation, and harmonicity is preserved under conformal maps). Applying this identity to $1-\RePart z$ and $\RePart z$ gives the two edge masses $1-x$ and $x$, which sum to one.
Conversely, for bounded continuous edge data,~\eqref{eq:poisson} yields a bounded harmonic extension continuous at every finite edge point (in disk coordinates, its kernel $\RePart[(e^{i\phi} + w_0)/(e^{i\phi} - w_0)]$ is harmonic and concentrates around $e^{i\phi_0}$ as $w_0 \to e^{i\phi_0}$).

For vertical Gaussian convolution, set $k_\varepsilon(s) = (\varepsilon\sqrt{\pi})^{-1} \exp(-s^2/\varepsilon^2)$.
For a bounded analytic $F$ continuous up to the edges, integrate $k_\varepsilon(u)F(z+iu)$ first over real $u$, then over $u=s+i(z-j)$, $s\in\R$. On this second line $z+iu=j+is$. Gaussian decay removes the distant vertical sides of the rectangle in $u$, which correspond to horizontal sides in the strip variable $z+iu$.
Testing against linear functionals extends this contour shift to Banach-valued functions; in particular, convolving an $(X, Y)$ strip function yields an entire $Y$-valued function bounded in~$Y$ on every bounded strip of real parts, with derivatives obtained by differentiating the Gaussian.

\emph{First direction ($[X, H]_{2t} \le [X, Y]_t$).}
For an $(X,Y)$ strip function of boundary bound~$1$, vertical convolution gives $j(a(z))$. The scalar analytic function $j(a(z))(a(1-\bar z)^*)$ pairs the two edges of the strip.
By symmetry and the two endpoint norms, its modulus is at most~$1$ on both edges, hence throughout the strip by the rectangle argument of Lemma~\ref{lem:hash}.
Evaluating on the middle line $z = 1/2 + iy$ gives $\|j(a(z))\|_H^2 \le 1$, and pointwise norm convergence in~$X$ together with lower semicontinuity in Lemma~\ref{lem:form-props} transfers this bound to the original function.
Multiplying first by $e^{\varepsilon(z - t)^2}$ makes both edges vanish at infinity and uniformly continuous, so the convolutions converge uniformly on both edges and hence uniformly in~$H$ on the middle line by the same scalar pairing, giving continuity into~$H$ on $\RePart z = 1/2$.
At $t = 1/2$ this already proves the first direction; for $t < 1/2$, restrict to $0 \le \RePart z \le 1/2$, rescale, and send $\varepsilon \downarrow 0$.

\emph{Reverse direction ($[X, Y]_t \le [X, H]_{2t}$).}
Let $L$ be any linear functional on~$Y$ bounded by the $[X, Y]_t$-norm.
It suffices to prove
\begin{equation}\label{eq:dual-bound}
  |L(f)| \le \|f\|_{[X, H]_{2t}} \qquad (f \in Y),
\end{equation}
because such functionals norm the strip infimum by Hahn--Banach (testing in $X^*$ shows the infimum dominates a multiple of $\|\cdot\|_X$ and is a norm; extending a real linear functional~$l$ bounded by the norm on a subspace~$W$ to a new direction~$v$ picks any value between $\sup_{w \in W}\{l(w) - \|w - v\|\}$ and $\inf_{w \in W}\{\|w + v\| - l(w)\}$, nonempty by $l(w + w') \le \|w - v\| + \|w' + v\|$, and Zorn's lemma plus complexification $l(u) - i l(iu)$ produces the full extension).

Map the strip conformally to the unit disk sending $t \mapsto 0$ as in~\eqref{eq:poisson}, with normalized arc length $d\lambda$ and boundary norm $\|\cdot\|_{\mathrm{edge}}$ equal to $\|\cdot\|_X$ on edge~$0$ and $\|\cdot\|_Y$ on edge~$1$.
We claim that every $Y$-valued analytic polynomial $F$ on the disk satisfies
\[
  |L(F(0))| \le \Bigl(\int \|F(\zeta)\|_{\mathrm{edge}}^2\,d\lambda\Bigr)^{1/2}.
\]
We first replace the piecewise continuous boundary norm by a strictly positive continuous majorant $b_0$ with arbitrarily close $L^2$-norm, raising it slightly and interpolating from above near the two edge junctions.
Fej\'er convolution with $|1+\cdots+e^{i(n-1)\phi}|^2/n$, followed by addition of the uniform error, approximates $\log b_0$ uniformly from above by a real trigonometric polynomial.
Writing this polynomial as $\RePart q$ with $q$ an analytic polynomial and $q(0)\in\R$, we multiply $F$ by $\exp(q(0)-q)$.
This preserves $F(0)$ and bounds both boundary norms by $\exp(q(0))$, which is at most $(\int \exp(2\RePart q)\,d\lambda)^{1/2}$ by Jensen's inequality; taking limits proves the claim.

By Hahn--Banach, extend $F \mapsto L(F(0))$ to a norm-at-most-$1$ linear functional $\Lambda$ on the quadratic direct sum of the two boundary $L^2$-spaces (completion of simple functions).
There exists a nonnegative scalar function $g$ with $\|g\|_{L^2(d\lambda)} \le 1$ such that
\[
  |\Lambda(F)| \le \int g \|F\|_{\mathrm{edge}}\,d\lambda.
\]
For nonnegative scalar $a$, consider the supremum of $\RePart\Lambda(F)$ subject to the pointwise bound $\|F\|_{\mathrm{edge}}\le a$.
This supremum is additive in $a$. Indeed, a function bounded by $a_1+a_2$ splits pointwise in the proportions of $a_1,a_2$ wherever their sum is positive, and conversely the two parts can be added.
The supremum is bounded by $\|a\|_2$, so Hilbert duality represents its real-linear extension by $g\in L^2$. No vector-valued Radon--Nikodym theorem is needed.

For each fixed $f \in Y$, the scalar functional $\Lambda(\cdot\,f)$ is represented by a scalar density $g_f$ satisfying $|g_f| \le g\|f\|_{\mathrm{edge}}$ almost everywhere, $\int g_f\,d\lambda = L(f)$, and $\int \zeta^n g_f\,d\lambda = 0$ for all $n \ge 1$.
The vanishing moments make the Poisson extension $G_f$ analytic, as one sees by expanding the geometric series of the disk Poisson kernel.
We transfer $G_f$ back to the strip and convolve vertically with $k_\varepsilon$ to obtain $G_{\varepsilon,f}$.

To use the shifted Gaussian formula with either edge density $g_f(j+is)$, we need both a boundary limit and control at infinity.
For the boundary limit we integrate a continuous function of Gaussian decay against~\eqref{eq:poisson} and exchange integrals.
As $x\to j$, the near-edge kernel concentrates at the same height and the far-edge mass vanishes.
The inner integrals are uniformly bounded by a constant times $e^{-\pi|s|}$, integrable against $|g_f|$ since $P_{t,j}(s)\asymp e^{-\pi|s|}$.
On any closed interior substrip,~\eqref{eq:poisson} bounds $|G_f(z)|$ by a constant times $e^{\pi|\ImPart z|}$.
Gaussian decay thus removes the distant horizontal sides in the strip variable, justifying the contour shift.

By the edge-$0$ formula and density of $Y$ in $X$, $f \mapsto G_{\varepsilon, f}(z)$ is represented by an entire $X^*$-valued function $a_\varepsilon(z) \in \calA$, with $\|a_\varepsilon(is)\|_{X^*} \le g_{\varepsilon, 0}(s)$ and $\|a_\varepsilon(1 + is)\|_{Y^*} \le g_{\varepsilon, 1}(s)$, where $g_{\varepsilon, j}$ is the vertical Gaussian convolution of the edge-$j$ restriction of~$g$.
Weighted Cauchy--Schwarz bounds these norms on the strip by a constant times $e^{\pi |s|/2}$.
Fix $\beta > 0$ and put $a(z) = e^{\beta(z - t)^2} a_\varepsilon(z)$ and $b_j(s) = |e^{\beta(j + is - t)^2}| g_{\varepsilon, j}(s)$, which are bounded, continuous, and vanish as $|s| \to \infty$.
Let $U$ be the harmonic extension of $b_j^2$.
On the middle line $z = 1/2 + iy$, the analytic scalar $j(a(z))(a(1 - \bar z)^*)$ has edge bounds $b_0(s) b_1(s)$ (as the adjoint preserves both dual norms by the embedding identity).
Because $P_{1/2 + iy, 0} = P_{1/2 + iy, 1}$ and $2 b_0 b_1 \le b_0^2 + b_1^2$, harmonic averaging gives $B_\mu(a(z)) \le U(z)$ on $\RePart z = 1/2$.

At $t = 1/2$ and $\|f\|_H \le 1$, this already gives $|G_{\varepsilon, f}(t)|^2 \le U(t)$ by the Hilbert dual norm.
For $t < 1/2$, take any $(X, H)$ strip function $F$ with boundary bound~$1$ and $F(2t) = f \in Y$, and apply the half-strip mean inequality to the analytic scalar $F(2z)(a(z))$ on $0 \le \RePart z \le 1/2$: its squared modulus is bounded on both half-strip edges by $U$, yielding
\[
  |G_{\varepsilon, f}(t)|^2 \le U(t)
  \le e^{2\beta} \sum_{j=0}^1 \int_{\R} P_{t, j}(s)\, g_{\varepsilon, j}(s)^2\,ds.
\]
As $\varepsilon\downarrow0$, interior continuity and the growth bound give convergence on the left to $|L(f)|^2$.
On the right, Cauchy--Schwarz bounds $g_{\varepsilon,j}(s)^2$ by the Gaussian convolution of $g^2$.
The bounded logarithmic derivative in~\eqref{eq:poisson} gives $P_{t,j}(s+y)/P_{t,j}(s)\le e^{C_t|y|}$.
The Gaussian average of this majorant tends to one, so the $\limsup$ of the sum is at most $\|g\|_{L^2}^2\le1$.
Sending $\beta \downarrow 0$ and scaling the boundary bound of~$F$ proves~\eqref{eq:dual-bound} and the proposition.
\end{proof}

\section*{Author Contributions and Use of AI}\addcontentsline{toc}{section}{Author Contributions and Use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

{\small\raggedright

}

\end{document}